\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,needspace}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\1}{\mathbf 1}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\ifdefined\pdflinkmargin\pdflinkmargin=0pt\relax\fi
\title{The Deterministic Communication Complexity\\of Edge versus Independent Set}

\author{{Shiva Kintali}\footnote{Email: \texttt{shiva.kintali@gmail.com}\ \ \ \ \ Homepage: \href{https://shivakintali.github.io/}{\nolinkurl{shivakintali.github.io}}  }}

\date{December 29, 2026}

\begin{document}
\maketitle
\begin{abstract}
The worst-case deterministic cost of edge versus independent set and
edge versus nonedge is $2\log n-\log\log n+O(1)$ on $n$-vertex
graphs, even for bipartite graphs. For the lower bound we recover a
random bipartite graph from a labeled protocol tree.

For red--blue edge intersection on dense linear $k$-uniform
hypergraphs with fixed $k\ge3$, we construct hosts on which a fair
independent coloring forces every protocol to use at least
$2\log n-\log\log n+\log(1+\bar b)-O_k(1)$ bits with high
probability. Here $\bar b$ is the mean opening length under a uniform
input of its sender. Matching opposite-color incidences controls all
message prefixes and gives a $2\log n-O_{k,r}(1)$ lower bound for
any fixed message budget $r$.

On any fixed dense linear host, a fair coloring forces a weighted
count of label pairs below cuts of at most $n$ nodes to be
$2^{\Omega(n^2/L)}$ on all but any fixed positive fraction of edges,
with high probability, when the protocol has $L=o(n^2)$ leaves.
On affine hosts, four messages save
$\Theta_k(\log\log n)$ bits over two with high probability.
We determine the cost to within an additive constant for a
four-message class with a bounded intermediate reply.
\end{abstract}


\noindent {\bf Use of AI}: The author discovered various parts of the proofs using Codex.

\section{Introduction}\label{sec:intro}
Let $G=(V,E)$ be a finite simple undirected graph, known to both parties.
Alice receives an edge $e\in E$. In \emph{edge versus independent set}
($\mathrm{EIS}_G$), Bob receives any independent set $I\subseteq V$.
In \emph{edge versus nonedge} ($\mathrm{ENE}_G$), his input is an
independent set of size two. Both problems output $1$ exactly when
$e\cap I\ne\varnothing$. Complementing the output gives the disjointness
convention at the same cost. Each domain is a Cartesian product of
the two input families.

All logarithms are binary. A deterministic protocol is an ordered
rooted binary tree. At an internal node the designated speaker chooses
the next branch by sending a bit determined by that node and the
speaker's input. The label at a leaf gives the output to both players.
For a Boolean communication matrix $B$, let $D(B)$ and $L(B)$ be
the minimum worst-case bit cost and the minimum number of reachable
leaves, respectively. Making the output public when only one designated
player knows it costs at most one extra bit. On an empty domain we
use depth zero and a single formal leaf.

A rectangle is a product of subsets of the two input families. The
pairs reaching any node form a rectangle because each bit restricts
only the sender's inputs. Thus the reachable leaves partition the
matrix into monochromatic rectangles. If $\Pi(B)$ is the minimum size
of any monochromatic rectangle partition, then $\Pi(B)\le L(B)$.
For a nonempty domain we may discard unreachable branches and contract
single-child nodes without increasing depth or leaf count.

\paragraph{Sharp bounds for graphs.}
Naming an edge and returning the answer costs at most
$2\log n+O(1)$ bits. The graph results determine the saving over
this bound to within an additive constant.
\Needspace{7\baselineskip}
\begin{theorem}\label{main}
For $n\to\infty$,
\[
 \max_{|V(G)|=n}D(\mathrm{EIS}_G)
 =2\log n-\log\log n+O(1),
 \qquad
 \max_{|V(G)|=n}D(\mathrm{ENE}_G)
 =2\log n-\log\log n+O(1).
\]
Each maximum has the same asymptotics when restricted to bipartite graphs.
For both problems the maximum leaf count is $\Theta(n^2/\log n)$, also
over bipartite graphs.
\end{theorem}

To state the random-instance bounds, let $G_P$ be the bipartite graph
whose cross-part adjacency matrix is the public $h\times h$ zero-one
matrix $P$. The problem $B_P$ has rows $(i,j)$ with $P_{ij}=1$ and
columns $(a,b)$ with $P_{ab}=0$. Its value is
\[
 B_P((i,j),(a,b))=\1_{\{i=a\}}+\1_{\{j=b\}} .
\]
The inputs are distinct cells, so at most one equality holds.
Thus $B_P$ is the restriction of $\mathrm{ENE}_{G_P}$ to Bob's
cross-part nonedges, and it also restricts $\mathrm{EIS}_{G_P}$.

\begin{theorem}\label{random}
If the entries of $P$ are independent fair bits, then with probability
tending to one as $h\to\infty$,
\begin{align*}
 D(B_P)&=2\log h-\log\log h+O(1),&
 L(B_P)&=\Theta(h^2/\log h),\\
 \rk_{\mathbb R} B_P&=\Theta(h),&
 \Pi(B_P)&=\Theta(h).
\end{align*}
For every $P$, the four quantities are bounded above by
$2\log h-\log\log h+O(1)$, $O(h^2/\log h)$, $2h$, and $4h$,
respectively, with absolute constants.
\end{theorem}

Kushilevitz and Weinreb~\cite[Definition~3.1]{KW} introduced the
cross-part decision problem $B_P$. Their relation $\mathrm{ENER}$
on the same inputs asks which coordinate, row or column, differs.
For parts of size $h$ a power of two, they count formulas for a
bit-finding search problem using the Karchmer--Wigderson
correspondence~\cite{KarchmerWigderson}. They then use a protocol
for $B_P$ to solve $\mathrm{ENER}$. Their estimates give, in particular,
\[
 D(B_P)\ \ge\ 1.12\log h-O(\log\log h)
\]
with high probability for a uniform mask~\cite[Claim~3.4,
Theorem~3.6 and Corollary~3.7]{KW}. See also Allender~\cite[Section~3.3]{All}.
Their Theorem~3.6 uses subtrees associated with vertices to bound the
cost of $\mathrm{ENER}$ in terms of $D(B_P)$. The discussion preceding
that theorem leaves a direct count for $B_P$ unresolved.

We obtain a direct count in Section~\ref{sec:graphs}. Refine the
accepting leaves to label each by its unique shared vertex. For
each vertex take the subtree formed by paths to leaves carrying
that label, using the vertex-subtree approach of
Kushilevitz and Weinreb~\cite[Section~3.1]{KW}. The new step uses
these trees in pairs. For a cell with two mixed endpoints, its holder
has a strategy that stays inside either endpoint's subtree whenever
that player moves at a node in the subtree reachable under the
strategy. The other player cannot have such a strategy,
since playing both strategies against one another would lead to a
leaf with two different labels. With high probability all vertices
of a random mask are mixed. The ordered tree, speaker assignments,
and leaf labels then recover the mask. Counting those descriptions
gives the $\Omega(h^2/\log h)$ leaf bound, which implies the depth
lower bound. The upper bound uses a prefix code for a weighted
biclique partition~\cite[Lemma~1]{CLT}. The shared-vertex rectangles
and the cross-part zero rectangles give the partition upper bound,
while an identity submatrix gives both the rank and partition lower
bounds.

Hrube\v{s} and Talebanfard~\cite[Section~4]{HT} study edge versus
independent set and edge versus nonedge with disjointness as the output
and give a linear-size partition for bipartite edge versus nonedge.
Kushilevitz and Weinreb~\cite[Remark~3.8]{KW} already partition the
intersecting pairs by their common vertex. For a different random
function, Kushilevitz, Linial and Ostrovsky~\cite{KLO} obtain a separation
approaching a factor of two between deterministic communication and
the logarithm of the partition number. For general Boolean matrices, G\"o\"os, Pitassi and Watson~\cite{GPW}
gave a superlogarithmic separation. Ambainis, Kokainis and
Kothari~\cite[Theorem~1.1]{AKK} give a nearly quadratic separation,
with $D(B)\ge(\log\Pi(B))^{2-o(1)}$ along a family of examples. In the cross-part edge-versus-nonedge setting,
Theorem~\ref{random} gives
$D(B_P)=2\log\Pi(B_P)-\log\log\Pi(B_P)+O(1)$ with high probability.
The minimum protocol leaf count exceeds the minimum rectangle partition
size by a factor of order $h/\log h$ on the same event.

\paragraph{Lower bounds for linear hypergraphs.}
Fix $k\ge3$. A $k$-uniform hypergraph has edges of size $k$, and it
is \emph{linear} if any two distinct edges share at most one vertex.
Let $H$ be such a hypergraph on $n$ vertices with edges colored
red or blue. Both $H$ and its coloring are public. Alice receives
a red edge and Bob a blue edge. The matrix $B_H$ records whether the two edges meet. Every
red edge can be paired with every blue edge, and linearity also
constrains pairs of edges of the same color. To view $B_H$ as a
restriction of clique versus independent set~\cite{Yannakakis},
join two vertices when they lie in a red edge. The red edges become
cliques, and linearity makes the blue edges independent sets.
The accepting entries of $B_H$ partition into at most $n$
rectangles by their unique shared vertex. For clique versus independent
set with unrestricted input sizes, Pabbaraju~\cite[Corollary~1.1]{Pabbaraju}
gives a worst-case $\Omega((\log n)^2)$ lower bound that already
holds for co-nondeterministic communication. Our hypergraph results
concern fixed edge size and quantify additive savings on specified hosts.

Theorem~\ref{thm:rounds} gives dense hosts on which, with high
probability over independent fair edge colors, every deterministic
protocol of depth $D$ satisfies
\[
 D\ge 2\log n-\log\log n+\log(1+\bar b)-O_k(1).
\]
Here $\bar b$ is the mean length of the opening message on a uniform
edge of its sender. Thus, for any fixed $c>0$, a protocol with
$\bar b\ge c\log n$ needs at least $2\log n-O_{k,c}(1)$ bits,
regardless of later interaction. If $M_1$ is the first message under
the same input distribution, the number of leaves of each output
is $\Omega_k(n^2(1+\mathsf H(M_1))/\log n)$, with entropy in bits.
With at most $r$ messages including the
answer, the saving over $2\log n$ is at most
$\min\{r\log(k/(k-2)),\log\log n\}+O_k(1)$.
Reaching depth $2\log n-\log\log n+O_k(1)$ on these hosts therefore
requires a first message of bounded mean length and
$\Omega_k(\log\log n)$ messages in the worst case.

Theorem~\ref{thm:prefix} gives bounds simultaneously over all prefixes
of the same intersecting executions. For any fixed $0<\delta\le1/2$,
on suitable hosts a fair coloring has the following property with
high probability. For each protocol there are at least $n^{1-\delta}$
disjoint families of intersecting red--blue pairs. Within each family
the pairs sharing a vertex $x$ form a matching between the two colors
through $x$. Each family covers all but $o(n^2)$ incidences $(e,x)$
in each color. If $B_j$ is the cumulative bit count through message $j$,
then on a uniform pair from any one family
\[
 \mathbb E\max_{j\ge1}\frac{B_j}{\alpha^j}
 =O_{k,\delta}\!\left(\frac{2^D\log n}{n^2}\right),
 \qquad \alpha=\frac{k}{k-2}.
\]
The proof charges decreases in the numbers of descendant leaves and
the loss of mixed vertices, those still present in an input of each
color. It uses assignment duality~\cite{Kuhn} to bound the total cost
of matching the incidences. Short descriptions of selected subtrees
predict the dual variables. Independent sampling and deletion give
a dense linear host and bound the number of exceptional edges in
each description. The density alone is classical~\cite{Rodl}. For the
exception count the proof uses the $O_k(h^{k/2})$ bound on the number
of $k$-cliques in a graph with $h$ edges~\cite{AlonSubgraphs}.

Proposition~\ref{prop:compare} applies to \emph{any} fixed dense linear
host. Choose a cut that meets each root-to-leaf path once, then refine
the accepting leaves and label each by its unique shared vertex.
For a candidate edge $e$ with all vertices mixed at the root, consider
the cut nodes reachable when each player uses a strategy that
preserves all still-mixed vertices of $e$ at its own moves, regardless
of its opponent's choices. At each such cut node, multiply the
multiplicities of the two least frequent labels from $e$ below the node.
Let $Q(e)$ be the sum of these products, or zero if $e$ has an
unmixed vertex at the root. With high probability over a fair
coloring, simultaneously for every protocol with $L=o(n^2)$
leaves and every cut of at most $n$ nodes, $Q(e)\ge2^{c n^2/L}$ for
at least a $1-\varepsilon$ fraction of the edges, for each fixed
$0<\varepsilon<1$. The constant $c>0$ depends on $k$, $\varepsilon$,
and the density lower bound. The proof compares two orders of the
refined leaves. Their agreements form a cograph with the classical
cotree decomposition~\cite{CorneilLerchsBurlingham}. The orders come
from direct and skew sums~\cite{BoseBussLubiw}. The indegrees of an
acyclic orientation encode the comparisons needed on the given
host~\cite[Chapter~4]{CorryPerkinson}.

\paragraph{Comparison with sparse set intersection.}
Kushilevitz and Weinreb~\cite{KWsmall} study a joint promise that the
intersection has size at most one, with arbitrary small sets as
inputs. Their lower bounds for the promise problem address a larger
domain. Linear uniform families also fall under the bounded VC-dimension
framework of Bhattacharya et al.~\cite{BCGMP}. Their VC dimension is
at most two, since shattering three vertices would require two
edges that contain the same vertex pair. The results here address
the additive term in the bit cost within the fixed linear family.
Miltersen, Nisan, Safra and Wigderson~\cite{MNSW} relate first-message
length and later communication via asymmetric round elimination.
Sa\u{g}lam and Tardos~\cite{ST}, Brody et al.~\cite{BrodyEtAl},
and Huang et al.~\cite{HPZZ} study round and communication tradeoffs for
randomized sparse disjointness, intersection, and related equality
problems. Hirahara, Ilango and Loff~\cite[Lemma~3]{HIL} compare
deterministic leaf counts at consecutive message budgets by adjoining
an XOR-equality gadget. Theorems~\ref{thm:rounds} and~\ref{thm:prefix}
keep the exact decision problem on the original host and permit
prefix-free messages of variable length.

\paragraph{Upper and lower bounds on affine hosts.}
Theorem~\ref{thm:rounds} gives dense hosts requiring $2\log n-O_k(1)$
bits at a budget of four transmissions under a fair coloring with
high probability. The affine transversal designs in
Section~\ref{sec:affine-all} admit a four-transmission protocol of
cost at most $2\log n-(\log\log n)/(k-1)+O_k(\log\log\log n)$ for
every coloring. On the affine hosts, two transmissions cost
$2\log n+O_k(1)$ with high probability under a fair coloring, so
allowing four saves $\Theta_k(\log\log n)$ bits
(Corollary~\ref{cor:two-four}). For distinct slopes in a fixed prime
field and independent fair colors, the optimum is
$2\log q-\tfrac12\log\log q-\tfrac12\log\log\log q+O_{p,k}(1)$
with high probability for Alice--Bob--Alice--Bob protocols whose
first reply from Bob has at most
$\lfloor\sqrt{\log q\,\log\log q}\rfloor$ bits, where $q=p^m$ and
$n=kq$. The proof uses weighted covers by red affine squares and a
matching lower bound for the specified protocol class
(Theorems~\ref{thm:affine} and~\ref{thm:affine-tight}).
The worst-case additive term under unrestricted interaction on
general linear hosts remains undetermined.

\paragraph{Organization.}
Section~\ref{sec:graphs} proves the graph results, and
Section~\ref{sec:hyper} extends reconstruction to linear hosts and
constructs dense examples attaining the graph bound.
Section~\ref{sec:rounds} proves the first-message and prefix bounds.
Its layered example shows that these prefix bounds can hold at
graph-level bit cost. Section~\ref{sec:affine-all} proves the affine
results. Appendix~\ref{app:binary} proves the cut bound and two
other constraints on binary protocols.

\section{Sharp bounds for graphs}\label{sec:graphs}
We obtain the graph upper bound by encoding a biclique partition.
For the lower bound we recover a random bipartite graph from a
labeled protocol tree. We then compare its minimum protocol leaf
count with its real rank and rectangle partition number.

\subsection{The biclique protocol}\label{upper}
A \emph{biclique} with shores $S$ and $C$ is the complete bipartite
subgraph on those disjoint vertex sets. Thus every edge between $S$
and $C$ is present in the host graph. The biclique uses the crossing
edges, regardless of edges of the host within either shore. Its weight
is $|S|+|C|$. In a biclique partition of $G$, each edge of $G$ belongs
to exactly one biclique.

\begin{lemma}[{Adapted from \cite[Lemma~1]{CLT}}]\label{weight}
For any integer $1\le t\le n$, every graph on $n$ vertices admits a
biclique partition of total weight at most
\[
                  \left\lceil\frac nt\right\rceil(n+t2^t).
\]
\end{lemma}
\begin{proof}
Orient each edge in one direction and partition the vertices into
$\lceil n/t\rceil$ blocks of size at most $t$. For a block $H$ put
\[
 S_H(v)=\{u\in H:u\to v\},\qquad C_{H,S}=\{v:S_H(v)=S\}.
\]
Whenever $S$ and $C_{H,S}$ are nonempty, take the biclique with
these shores. They are disjoint because $v\notin S_H(v)$, and every
crossing edge is oriented from $S$ to $C_{H,S}$. An oriented edge
$u\to v$ belongs to the biclique specified by the block containing
$u$ and the set $S_H(v)$. No other biclique contains the edge,
since any biclique containing it must use its tail in the first shore
and its head in the second. At a fixed block the second shores are
disjoint and contribute at most $n$ in total. There are at most $2^t$
first shores, each of size at most $t$. Summing over blocks gives
the bound.
\end{proof}

\begin{lemma}\label{code}
A biclique partition of positive total weight $W$ gives a protocol for
$\mathrm{EIS}_G$ of depth at most $\log W+5$.
\end{lemma}
\begin{proof}
Give a biclique of weight $w$ a codeword of length
$\ell(w)=\lceil\log(W/w)\rceil$. The lengths satisfy
$\sum 2^{-\ell(w)}\le\sum w/W=1$, with one term for each biclique.
To see that a prefix-free code exists, assign words in nondecreasing
order of length. At length $\ell$, an earlier word of length $j$
excludes $2^{\ell-j}$ words. Including the term for the new word
in the sum shows that at most $2^\ell-1$ words are excluded.

Alice sends the codeword of the biclique containing her edge.
Bob's independent set meets at most one shore, since every crossing
edge is present. He uses two bits to name that shore or to report
that neither shore is met. In the latter case the transcript already
determines output zero. Otherwise, Alice sends the index of her
edge's endpoint in the named shore, using at most $\lceil\log w\rceil$
bits. Bob sends one bit indicating whether that vertex belongs to
his independent set. This is the answer, since the other endpoint
lies in the other shore. The worst-case cost is bounded by
\[
 \lceil\log(W/w)\rceil+2+\lceil\log w\rceil+1
                         \le\log W+5. \qedhere
\]
\end{proof}
For $n\ge4$, take $t=\lfloor(\log n)/2\rfloor$ in
Lemma~\ref{weight}. Then $\lceil n/t\rceil=O(n/\log n)$ and
$t2^t=O(\sqrt n\log n)=O(n)$. Thus $W=O(n^2/\log n)$, giving
\[
              D(\mathrm{EIS}_G)\le 2\log n-\log\log n+O(1).
\]
A binary tree of depth $d$ has at most $2^d$ leaves, so
$L(\mathrm{EIS}_G)=O(n^2/\log n)$. If the graph has no edges, the
empty-domain convention gives both bounds. Restricting Bob's inputs
gives the same estimates for $\mathrm{ENE}_G$ and, on the graph $G_P$
with $n=2h$, for $B_P$.

\subsection{Recovering the mask from a protocol tree}\label{sec:recover}
View the cells of $P$ as the edges of the complete bipartite graph
with two parts of size $h$. Color the $1$-cells red and the $0$-cells
blue. A vertex is \emph{mixed} if it is incident with both colors,
equivalently if the corresponding row or column is nonconstant.
An accepting input pair shares exactly one vertex. Kushilevitz and
Weinreb~\cite[Claim~3.9]{KW} bound the number of possible shared
vertices at a leaf by two in either part. The following refinement
identifies the shared vertex at each accepting leaf.

\begin{lemma}\label{stars}
An $L$-leaf protocol for $B_P$ can be refined to at most $4L$
reachable leaves so that each accepting leaf has one vertex shared
by all input pairs reaching it.
\end{lemma}
\begin{proof}
Discard unreachable branches. At an accepting leaf the inputs form
a nonempty rectangle $\mathcal R\times\mathcal B$, with $\mathcal R$
red and $\mathcal B$ blue. Each red edge in this rectangle meets
each blue edge. The two edges of a pair are distinct by their colors.

If either family is a singleton, its edge is fixed by the transcript.
The other player sends one bit to specify the common endpoint.

Otherwise, suppose a family contains two disjoint edges $(i,j)$ and
$(a,b)$. An edge of the opposite family that meets both can only be
$(i,b)$ or $(a,j)$. The holder of that edge sends one bit to identify
it, and the first player sends one bit to specify the common endpoint
of the actual input edges.

In the remaining case each family contains at least two edges, and
edges within each family intersect pairwise. Two distinct edges of
$\mathcal R$ share a vertex $v$. Their other endpoints lie in the
same part, so an edge of $\mathcal B$ meeting both must contain $v$.
Now take two distinct edges in $\mathcal B$. They share $v$, and the
same argument forces every edge of $\mathcal R$ to contain $v$.
The original leaf already determines the shared vertex.

The refinement adds at most two bits at any accepting leaf, replacing
it with at most four reachable accepting leaves. Rejecting leaves
need no refinement.
\end{proof}

Label each refined accepting leaf by its shared vertex and each
rejecting leaf by a null symbol. Keep the ordered tree, its internal
speaker labels and its leaf labels. The local rules deciding which
bit to send are omitted.

\Needspace{6\baselineskip}
\begin{lemma}\label{recover}
If every vertex is mixed, these data determine $P$ uniquely.
\end{lemma}
\begin{proof}
For each vertex $v$, let $T_v$ be the union of the paths from the
root to leaves labeled $v$. Since $v$ is mixed, there is a legal
input pair sharing $v$, so $T_v$ contains the root. A strategy for
a player chooses a branch at each node where that player speaks.
A node is reachable under the strategy if the strategy's choices
agree with the path to it at every earlier node of that player.
We say that the strategy \emph{respects} $T_v$ if at each of the
player's reachable nodes in $T_v$ it chooses a child in $T_v$.

An actual input containing $v$ gives a strategy respecting $T_v$.
For Alice, take a node in $T_v$ where she speaks and which is reachable
with her input. A descendant leaf labeled $v$ is reached by some
legal pair, whose Bob input contains $v$. Use that Bob input together
with the actual Alice input. This pair reaches the chosen node
because each input agrees with its player's earlier moves.
It shares only $v$, so its leaf is labeled $v$. Alice's choice
at the node therefore stays in $T_v$. The same argument applies
to Bob.

For a cell with endpoints $u,v$, its holder's strategy respects
both $T_u$ and $T_v$. Two opposing strategies respecting both
cannot exist. Playing such strategies against one another would
keep the path inside both subtrees, starting at their common root,
and the leaf would need two different labels. Thus to recover the
cell, assign it color red if Alice has a strategy respecting both
subtrees, and blue otherwise. This test uses only the labeled
tree and recovers every cell of $P$.
\end{proof}

\begin{prop}\label{counting}
There is an absolute $c>0$ such that if the entries of $P$ are
independent fair bits, then $L(B_P)\ge c h^2/\log h$ with probability
tending to one as $h\to\infty$.
\end{prop}
\begin{proof}
The probability of an unmixed vertex is at most $4h2^{-h}$ by a
union bound over the $2h$ rows and columns, each constant with
probability $2^{1-h}$. For an integer $s\ge1$, consider the masks
with all vertices mixed and $L(B_P)\le s$. By Lemmas~\ref{stars}
and~\ref{recover}, each such mask has a description with at most
$4s$ leaves that determines the mask uniquely. After pruning
unreachable nodes and contracting unary nodes, the described
tree is full binary. These operations leave the refined protocol
correct and preserve the shared-vertex labels of its reachable
accepting leaves.

A full ordered binary tree with $\ell$ leaves has $\ell-1$
internal nodes. Its list of node types in preorder uses $2\ell-1$
bits and specifies its shape by reading two subtrees after each
internal node. The speaker labels
and the leaf labels contribute at most $2^{\ell-1}$ and
$(2h+1)^\ell$ choices, respectively. Thus, for fixed $h$, the
total number of descriptions is at most
\[
 \sum_{\ell=1}^{4s}4^\ell 2^{\ell-1}(2h+1)^\ell
 \le 2(24h)^{4s}
 \le (48h)^{4s}.
\]
The first inequality uses $2h+1\le3h$ and the geometric sum.
For $s=\lfloor h^2/(16\log h)\rfloor$ and sufficiently large $h$,
we have $4s\log(48h)\le h^2/2$. All $2^{h^2}$ masks are equally
likely, and each labeled tree accounts for at most one mask with
all vertices mixed. It follows that
\[
             \Pr[L(B_P)\le s]\le 4h2^{-h}+2^{-h^2/2}.
\]
This proves the claimed lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{counting} gives a mask with
$L(B_P)=\Omega(h^2/\log h)$ for every sufficiently large $h$.
Any protocol of depth $d$ has at most $2^d$ leaves, so
\[
            D(B_P)\ge \log L(B_P)
                  \ge 2\log h-\log\log h-O(1).
\]
Take $h=\lfloor n/2\rfloor$ and pad $G_P$ with an isolated vertex
if $n$ is odd. The problem $B_P$ is a restriction of both graph
problems on the resulting bipartite graph. Restricting a protocol
cannot increase depth or reachable leaf count. Since
$\log h=\log n-O(1)$, these are the required lower bounds on
the maxima over bipartite graphs. Subsection~\ref{upper} gives
the matching upper bounds for all graphs.
\end{proof}

\subsection{Rectangle partitions and rank}\label{sec:partition}
\begin{proof}[Proof of Theorem~\ref{random}]
The bit and leaf bounds follow from Subsection~\ref{upper},
Proposition~\ref{counting}, and $D(B_P)\ge\log L(B_P)$.

For each vertex $v$, take the rectangle of red edges through $v$
against blue edges through $v$. These rectangles cover every
entry equal to one, and they are disjoint because two input edges
share at most one vertex.
Each rectangle indicator is the outer product of a row-family
indicator and a column-family indicator. Summing these at most
$2h$ indicators gives $B_P$, so $\rk_{\mathbb R}B_P\le2h$ for
every $P$.

For the zero entries, adapt the bipartite construction of
Hrube\v{s} and Talebanfard~\cite[Remark~4.5]{HT} to cross-part
nonedges. For a row $(i,j)$ and column $(a,b)$, inspect the
cross cell $(a,j)$. The following two kinds of rectangles use
only legal rows and columns.
\begin{itemize}
\item Fix $a$. Take the rows $(i,j)$ with $i\ne a$ and $P_{aj}=1$
against all columns $(a,b)$ with first coordinate $a$.
Since $P_{ab}=0$, equality $j=b$ is impossible.
\item Fix $j$. Take all rows $(i,j)$ with second coordinate $j$
against the columns $(a,b)$ with $b\ne j$ and $P_{aj}=0$.
Since $P_{ij}=1$, equality $i=a$ is impossible.
\end{itemize}
Both kinds therefore contain only zeros. Conversely, a zero
entry has $i\ne a$ and $j\ne b$. It belongs to the first kind
when $P_{aj}=1$ and the second when $P_{aj}=0$, with its index
$a$ or $j$ fixed by the entry. This partitions the zeros into
at most $2h$ rectangles. Including the one-rectangles gives
$\Pi(B_P)\le4h$.

For the matching lower bounds, let $I=\{i:P_{i1}=1\}$.
Under independent fair bits, $|I|$ has mean $h/2$ and variance
$h/4$. Chebyshev's inequality gives $\Pr[|I|<h/4]\le4/h$.
With probability at least $1-4h2^{-h}$ all the vertices are
mixed. On the intersection of these two events, for each
$i\in I$ choose $b_i\ne1$ with $P_{i b_i}=0$. The rows $(i,1)$
and columns $(i,b_i)$ for $i\in I$, in the same order, form an
identity submatrix. Indeed the second coordinates never agree
on this submatrix, and the first coordinates agree exactly on
its diagonal. Therefore $\rk_{\mathbb R}B_P\ge h/4$.
In any monochromatic rectangle partition, the indicators of
the rectangles of ones sum to $B_P$. By rank subadditivity
there must be at least $\rk_{\mathbb R}B_P$ such rectangles, so
$\Pi(B_P)\ge h/4$ as well.
\end{proof}

\section{Extension to linear hypergraphs}\label{sec:hyper}
Let $H$ have $n$ vertices and $m$ edges, each of size $k$, with
$k\ge2$ fixed. Assume $H$ is linear, so distinct edges meet in at
most one vertex. Give each edge one color, red or blue. The
communication matrix $B_H$ has red edges as rows,
blue edges as columns, and entry $1$ exactly when the two edges
intersect. The host and its coloring are public. Call a vertex
\emph{mixed} if it belongs to an edge of each color.

\subsection{Reconstruction on a fixed host}
\begin{theorem}\label{thm:linear}
Color the edges of any fixed linear host independently red or
blue with probability $1/2$ each. For every integer $\ell\ge1$,
\[
 \Pr[L(B_H)\le\ell]\le 3^n\bigl(16(n+1)\bigr)^{k^3\ell}\,2^{-m}.
\]
In particular, if $m=\Theta(n^2)$, then with high probability
\[
 L(B_H)=\Omega_k(m/\log n),\qquad
 D(B_H)\ge \log m-\log\log n-O_k(1).
\]
For every coloring, $L(B_H)\le 2\max\{1,m\}$ and
$D(B_H)\le\lceil\log\max\{1,m\}\rceil+1$.
\end{theorem}
\begin{proof}
We first refine the reachable accepting leaves of a protocol for
$B_H$. At such a leaf, fix a red edge $e_0$ in its rectangle. The
choice of $e_0$ is public once the leaf is reached. Bob sends the
index in $e_0$ of the unique vertex $v$ shared by $e_0$ and his edge.
The blue edges in this branch all contain $v$ and are pairwise
disjoint away from $v$. If there are more than $k$ of them, every
red edge in the rectangle contains $v$. A red edge avoiding $v$
could meet at most $k$ of these blue edges, yet every red edge
must meet all of them. In this case label the new leaf by $v$.
Otherwise Bob identifies his blue edge among at most $k$ options
and Alice identifies its unique vertex in common with her edge.

Each of the at most three messages has at most $k$ choices and can
be sent in at most $\lceil\log k\rceil$ bits using fixed-length
indices. After pruning unreachable branches, each original
accepting leaf gives at most $k^3$ refined leaves and the depth
increases by at most $3\lceil\log k\rceil$. Rejecting leaves get
a null label. For any node, the vertex labels below it are
exactly the vertices that occur in some possible red input and
some possible blue input at that node. Indeed, any two such inputs
containing a given vertex can be paired there because the input
pairs form a rectangle. Their shared vertex is then the label of
the reached leaf.

Retain the ordered tree, the speaker at each internal node and
the leaf labels, as in Lemma~\ref{recover}. Also record for each
vertex whether it is mixed or incident with just one color,
assigning either single-color type to isolated vertices. The color
of an edge containing an unmixed vertex is given by that vertex's
type. If all vertices of an edge are mixed, choose any two of them,
say $u,v$. The holder of the edge has a strategy respecting both
label subtrees $T_u,T_v$ by the argument of Lemma~\ref{recover}.
That argument applies because the domain is a Cartesian product
and any intersecting red--blue pair has a unique shared vertex.
If both players had such strategies, playing them against one
another would end at a leaf carrying both labels. Thus the
labeled tree determines the holder and hence the color of the
edge. The reconstruction also covers an empty input domain,
where the single-color vertex types determine every edge color
and the tree consists of a null leaf.

There are at most $3^n$ records of vertex types. With at most
$\ell$ original leaves, the refined tree has at most $k^3\ell$
leaves. Prune unreachable branches and contract unary nodes
before counting shapes. As in Proposition~\ref{counting},
the number of full ordered trees with speakers and labels is at
most
\[
 \sum_{i=1}^{k^3\ell}4^i 2^{i-1}(n+1)^i
     \le \bigl(16(n+1)\bigr)^{k^3\ell}.
\]
Here the $n+1$ labels are the vertices and the null symbol.
Each record determines at most one coloring of the fixed host.
Dividing by the number $2^m$ of equally likely colorings proves
the probability estimate. For $m=\Theta(n^2)$ take
$\ell=\lfloor m/(4k^3\log(16(n+1)))\rfloor$. The failure probability
is then at most $3^n2^{-3m/4}=o(1)$, giving the leaf bound and,
since $D(B_H)\ge\log L(B_H)$, the depth bound.

For the upper bounds on a nonempty domain, Alice names her red
edge in at most $\lceil\log m\rceil$ bits and Bob sends the
answer bit. Each possible red edge gives at most two leaves,
so there are at most $2m$ in total. An empty domain has depth
zero and a single formal leaf.
\end{proof}

Linearity gives $m\binom{k}{2}\le\binom n2$, since every vertex
pair belongs to at most one edge. The bit upper bound is therefore
at most $2\log n+O_k(1)$ for every linear host. On a fixed dense
host the random-coloring lower bound is $2\log n-\log\log n-O_k(1)$,
where the additive constant may also depend on the density lower
bound. We next construct dense examples that attain this lower
end of the interval. The graph proof cannot be applied by
partitioning a linear host into complete $k$-partite
$k$-uniform hypergraphs. For $k\ge3$, any such subhypergraph with
more than one edge has two edges that agree in $k-1$ parts.

\subsection{A family attaining the graph bound}\label{sec:layers}
For every fixed $k\ge3$ and arbitrarily large $n$, there are
colored linear $k$-uniform hypergraphs with $\Theta_k(n^2)$
edges such that
\[
 D(B_H)=2\log n-\log\log n+O_k(1),\qquad
 L(B_H)=\Theta_k(n^2/\log n).
\]
Every vertex in these examples has degree $\Omega_k(n)$ in each
color. The construction chooses the host and its coloring together.

Put $r=k-1$. For a prime power $q\ge k$, take disjoint sets $X_i,Y_i$
for $1\le i\le r$ and $Z_{ij}$ for $1\le i\ne j\le r$, each a
copy of $\mathbb F_q$. Choose distinct nonzero scalars
$c_1,\ldots,c_r\in\mathbb F_q$. Independently for each $i$, choose
a $q\times q$ mask $P_i$ of independent fair bits indexed by
$\mathbb F_q^2$. The cell $(a,b)$ of $P_i$ gives one edge in
layer $i$. It contains the vertices with labels $a$ in $X_i$
and $b$ in $Y_i$. If $P_i(a,b)=1$, the edge is red and for each
$j\ne i$ it contains $a+c_j b$ in $Z_{ij}$. If $P_i(a,b)=0$,
the edge is blue and for each $j\ne i$ it contains $a+c_j b$
in $Z_{ji}$. Each edge has $2+(r-1)=k$ vertices.

\paragraph{Linearity and degrees.}
Within a layer and color, two specified coordinate values determine
$(a,b)$. The corresponding linear forms come from
$a$, $b$, and $a+c_j b$, and any two are linearly independent
because the $c_j$ are nonzero and distinct. Thus different cells in
the same layer and color cannot share two vertices. Opposite colors
in one layer use different $Z$-sets, and agreement in both
$X_i$ and $Y_i$ would mean they came from the same cell. Different
layers of the same color use disjoint sets. Finally a red edge in
layer $i$ and a blue edge in layer $j\ne i$ have only $Z_{ij}$
in common among their coordinate sets, so they can meet in at most
one vertex. These cases also ensure that no two cells give the
same edge.

There are $n=r(r+1)q$ vertices and $m=rq^2$ edges. For a vertex in
$X_i$ or $Y_i$, each of the $q$ cells with the given coordinate
value contributes to its degree in exactly one color. For a vertex
in $Z_{ij}$, its possible red edges are in layer $i$ and its
possible blue edges are in layer $j$. In each layer the specified
value of the corresponding nonzero linear form has $q$ preimages.
Thus each degree in a specified color, at any vertex, has
distribution $\operatorname{Bin}(q,1/2)$. The probability that
it is less than $q/4$ is at most
$2^{q/4}(3/4)^q$, by applying Markov's inequality to $2^{-X}$
for $X\sim\operatorname{Bin}(q,1/2)$. A union bound over the
$2n$ vertex-color choices proves the degree claim with high
probability.

\paragraph{Communication bounds.}
Restrict both players to any one layer $i$. The inputs can meet
only in $X_i$ or $Y_i$, so the restricted matrix is $B_{P_i}$.
Already one fixed layer gives the claimed bit and leaf lower
bounds with high probability by Theorem~\ref{random}.

For the upper bound the players first exchange their layer
indices using $2\lceil\log r\rceil$ bits. If they are in the
same layer, use the graph protocol of Lemma~\ref{code} for the
bipartite graph with mask $P_i$. This takes at most
$2\log q-\log\log q+O(1)$ more bits. If they are in different
layers $i,j$, their only possible intersection is in $Z_{ij}$.
Alice sends her label there and Bob sends the equality bit,
at a cost of at most $\lceil\log q\rceil+1$. Since
$n=r(r+1)q$ and $k$ is fixed, the maximum cost is at most
$2\log n-\log\log n+O_k(1)$ for sufficiently large $q$. This
also bounds the minimum leaf count by $O_k(n^2/\log n)$.
The lower bounds and the degree event hold together with
probability tending to one, yielding the asserted examples.

\section{Lower bounds for early messages}\label{sec:rounds}
The graph protocol in Section~\ref{sec:graphs} saves
$\log\log n-O(1)$ bits over $2\log n$ with a fixed number of
messages. For each fixed $k\ge3$ we construct linear $k$-uniform
hosts on which reaching that bit cost requires many messages and
an opening message of bounded mean length.

In this section and Section~\ref{sec:affine-all}, each transmission,
including any transmitted answer, counts as one message. At each
transcript the protocol either stops with a specified
output or designates a speaker whose possible messages form a prefix-free
set. A message with only one possible value may be empty.
We consider finite protocol trees and discard unreachable transcripts.
Write $D$ for the worst-case bit cost of the protocol and $L^+,L^-$
for its numbers of accepting and rejecting leaves.
Put
\[
 z=\log n,\qquad \alpha=\frac{k}{k-2},\qquad w=\min\{L^+,L^-\}.
\]
Let $M_1$ be the opening message for a uniform input edge of the first
speaker. Write $\bar b$ for its expected length and $\mathsf H(M_1)$
for its entropy in bits.

\begin{theorem}\label{thm:rounds}
Fix $k\ge3$. For every sufficiently large $n$ there is a linear
$k$-uniform host on $n$ vertices with $m=\Theta_k(n^2)$ edges on which,
with high probability under independent fair coloring, the following
bounds hold simultaneously for all protocols.
With arbitrary interaction,
\begin{equation}\label{eq:opening}
 w\ge c_k\,\frac{n^2}{z}\bigl(1+\mathsf H(M_1)\bigr),
 \qquad
 D\ge 2z-\log z+\log(1+\bar b)-O_k(1).
\end{equation}
If at most $r$ messages are used, for an integer $r\ge1$, then also
\begin{equation}\label{eq:budget}
 w\ge c_k\,\frac{n^2}{\min\{\alpha^r,z\}},
 \qquad D\ge 2z-\min\{r\log\alpha,\log z\}-O_k(1).
\end{equation}
\end{theorem}

For each fixed budget $r\ge2$, sending an edge index and returning
the answer is optimal on these hosts to within $O_{k,r}(1)$ bits. For every
fixed $c>0$, a protocol with $\bar b\ge c\log n$ has
$D\ge 2\log n-O_{k,c}(1)$ regardless of later interaction.
At the other extreme, depth $2\log n-\log\log n+O_k(1)$ requires
$\bar b=O_k(1)$ and at least $(\log\log n)/\log\alpha-O_k(1)$
messages in the worst case. A long message can be split into one-bit
transmissions by the same speaker. The next theorem controls all
message prefixes on the same set of executions, including such
one-bit prefixes.

\subsection{A bound along intersecting input pairs}
At a transcript $v$, let $w_v$ be the smaller of the two leaf counts
below $v$. Let $W_v$ consist of the vertices that are mixed there,
meaning they occur in a possible red input and a possible blue input.
The input families shrink along each path, so the sets $W_v$ do too.
Also,
\begin{equation}\label{eq:mass}
                 \sum_{v\text{ child of }u} w_v\le w_u
\end{equation}
because each output's leaf count is the sum of that count over the
children. For an intersecting red--blue pair $(e,f)$, write $v_j$ for
the transcript after $j$ messages and $B_j$ for the bits sent through
that transcript. After termination use the final leaf and final bit
count for all subsequent $j$. For $w\ge1$ put
\[
 \lambda_j(e,f)=
 \begin{cases}
  \log\bigl(w/\max\{1,w_{v_j}\}\bigr),&e\cup f\subseteq W_{v_j},\\
  \log w,&\text{otherwise},
 \end{cases}
 \qquad
 Z(e,f)=\max_{j\ge1}\frac{\lambda_j(e,f)}{a_j},
\]
where $a_0=0$ and $a_j=\alpha a_{j-1}+j^2$ for $j\ge1$.
In particular $a_1=1$ and $a_j=\Theta_k(\alpha^j)$, since
$a_j/\alpha^j=\sum_{i=1}^j i^2/\alpha^i$.
For example, if $Z\le C$ and $C a_j<\log w$, then all vertices of
both inputs are still mixed after $j$ messages and each leaf count
there is at least $w2^{-C a_j}$.

\Needspace{13\baselineskip}
\begin{theorem}\label{thm:prefix}
Fix $k\ge3$ and $0<\delta\le1/2$. One can choose the hosts in
Theorem~\ref{thm:rounds} so that, with high probability over independent
fair edge colors, every protocol
has $w=\Omega_k(n^2/z)$ and admits at least $n^{1-\delta}$ pairwise
disjoint sets $\mathcal M$ of intersecting red-blue input pairs with
the following properties. In each set, at each vertex $x$, the pairs
meeting at $x$ form a matching between the red and blue edges through
$x$. Counting incidences $(e,x)$ with $x\in e$, the total number
unmatched on either side is $O_k(n^{2-\delta/2}\sqrt z)$. For each
$\mathcal M$,
\begin{equation}\label{eq:transport}
 \sum_{(e,f)\in\mathcal M} Z(e,f)\le C_{k,\delta}\,wz,\qquad
 \mathbb E_{\mathcal M}\max_{j\ge1}\frac{B_j}{a_j}
       \le C_{k,\delta}\,\frac{2^D z}{n^2},
\end{equation}
where the expectation is uniform on $\mathcal M$.
\end{theorem}

At depth $2z-\log z+O_k(1)$, choose uniformly from the union of
the matchings. Each matching has $\Theta_k(n^2)$ pairs, so each pair
has probability $O_k(n^{-3+\delta})$. The expectation of
$\max_j B_j/a_j$ remains $O_{k,\delta}(1)$ by~\eqref{eq:transport}.
The distribution can depend on the protocol.

The message-budget bound uses the cost of reaching a leaf on these
matched executions. The opening-message bound uses their first
prefix and the fact that the matching covers almost all incidences.

\begin{proof}[Derivation of Theorem~\ref{thm:rounds} from Theorem~\ref{thm:prefix}]
Use $\delta=1/2$ and one set $\mathcal M$. Each matched pair uses one
incidence of each color. Of the $km$ incidences in total, all but
$o(m)$ are matched, so $|\mathcal M|=km/2-o(m)$ and each color
has $m/2+o(m)$ edges.
After $r$ messages in a protocol with that budget, $w_{v_r}=0$, hence
$Z\ge(\log w)/a_r$. Since $\log w=\Omega(z)$, the first bound
in~\eqref{eq:transport} gives $w=\Omega_k(n^2/\alpha^r)$.
Combining with $w=\Omega_k(n^2/z)$ and $D\ge\log w$ proves~\eqref{eq:budget}.

For the first message, average over incidences of the first speaker,
which gives the uniform edge average. With $\delta=1/2$, the
unmatched fraction of these incidences is $O_k(n^{-1/4}\sqrt z)$.
If $D\le2z$, their contribution to $\bar b$ is $o(1)$, as each
opening message has at most $D$ bits. On the matched incidences,
$B_1$ is the opening length and $a_1=1$, so~\eqref{eq:transport}
bounds their mean by $O_k(2^D z/n^2)$. For $D>2z$ use
$\bar b\le D\le 2z\,2^{D-2z}$, where the last inequality follows
from $1+x/(2z)\le 2^x$ for $x=D-2z\ge0$ and $z\ge1$.
In both cases $1+\bar b=O_k(2^D z/n^2)$ since
$2^D\ge w=\Omega_k(n^2/z)$. Taking logarithms gives the depth
bound in~\eqref{eq:opening}.

For the entropy bound, give each possible opening transcript $v$
mass $w_v/(2w)$ and distribute the remaining mass uniformly.
This defines a probability distribution by~\eqref{eq:mass}, and
the uniform part has mass at least $1/2$. The first message depends
only on the sender's edge, so there are at most $m$ possible
messages. The negative logarithm of the assigned probability is
therefore at most $1+\log m$ everywhere. If $w_v>0$, it is also at
most $1+\log(w/w_v)\le1+\lambda_1$. For matched incidences with
$w_v=0$, use $1+\log m=O_k(\log w)$ and $\lambda_1=\log w$.
The entropy of $M_1$ is bounded by the mean negative logarithm
of the assigned probabilities, by concavity of $\log$.
The unmatched incidences contribute at most
$O_k(n^{-1/4}\sqrt z)(1+\log m)=o(1)$ to this mean.
For the rest, $\lambda_1\le Z$ since $a_1=1$, so the first bound
in~\eqref{eq:transport} gives
$\mathsf H(M_1)=O_k(1+wz/n^2)=O_k(wz/n^2)$, as required.
\end{proof}

\subsection{Encoding a rectangle using either leaf count}
We first establish the local form of reconstruction needed in the proof.
At a transcript $v$ choose one player $X$. We want a graph $G_v$ on
$W_v$ such that
\begin{enumerate}
\item for every possible input $e$ of $X$ at $v$, the set $e\cap W_v$
is a clique in $G_v$, and
\item no possible input of the other player at $v$ contains a pair of $G_v$.
\end{enumerate}

\begin{lemma}\label{lem:local}
Such a graph, including its vertex set, can be described without the
host in $O_k((1+w_v)z)$ bits. If the rectangle is all zero, the graph
is empty. If it is all one, $|W_v|\le k^3$.
\end{lemma}
\begin{proof}
Suppose first that a protocol for the rectangle has $A>0$ accepting
leaves. Expand messages into bits. Refine each accepting leaf as in
Theorem~\ref{thm:linear} and retain only the paths to labeled leaves.
The set of labels is $W_v$ by the Cartesian domain. Contract unary
nodes. For any two labels the strategy test of Lemma~\ref{recover}
is unchanged. At a removed node owned by the player under test, the
only surviving child preserves every label present there. At an
opponent node a deleted branch has no label and imposes no further
condition. Thus strategies can be projected to the smaller tree or
extended back along the surviving children.

Join two vertices when $X$ has a strategy respecting both label
subtrees. A possible $X$-input containing both vertices supplies
such a strategy. If an input of the other player contains both,
that player's strategy respects the two subtrees and precludes a
strategy for $X$, by Lemma~\ref{recover}.
The tree shape, speakers and labels take $O_k(Az)$ bits because at
most $k^3A$ leaves remain. An all-one rectangle admits the single-leaf
protocol before refinement. An all-zero rectangle has $W_v=\varnothing$.

Now suppose the original protocol has $N>0$ rejecting leaves. In
its binary tree retain the paths to these leaves, pruning unreachable
branches first. The retained tree has $N-1$ branching nodes and at
most $2N-1$ maximal runs of nodes with just one retained child.
Indeed, suppressing all unary nodes leaves a tree with $2N-2$
edges, and each run occurs along one of these edges or above
the new root. In a run let
$U\times V$ be the rectangle on entry and $U'\times V'$ the
rectangle at its far end. Every pair outside $U'\times V'$ within
$U\times V$ must be accepted, since it leaves the retained tree.
Test membership in $U'$ and $V'$ successively, accepting at the
first failure and continuing otherwise. This costs at most two
accepting leaves per run. Keeping the branching tests produces
a protocol for the same rectangle with at most $4N$ accepting
leaves. Its depth is immaterial for this encoding. Using the
cheaper description proves the lemma. We will also use the
consequence that a nonconstant rectangle has a protocol with
at most $5w_v$ total leaves. Apply the same run replacement to
the paths leading to the less frequent output.
\end{proof}

Apply the lemma to the root with $X$ equal to Alice. For an edge
with all vertices mixed, any pair of its vertices determines the
edge color. The root graph contains the pair if the edge is red
and omits it if the edge is blue. The three vertex types from
Theorem~\ref{thm:linear} determine the colors of the remaining
edges. Thus, for any fixed host with $m\ge c'_k n^2$, a coloring
admitting $w\le l$ can be recovered from $O_k(n+(1+l)z)$ bits.
Take $l=\lfloor c''_k n^2/z\rfloor$ with $c''_k$ small enough that
the descriptions use at most $m/2$ bits for all sufficiently
large $n$. Under independent fair colors at most an
$O(2^{-m/2})$ fraction of colorings admit such a description.
Consequently, with high probability,
\begin{equation}\label{eq:baseline}
                       w=\Omega_k(n^2/z)
\end{equation}
simultaneously for all protocols. This also excludes constant matrices.

\subsection{Selecting the host and recording prefixes}
To prove Theorem~\ref{thm:prefix}, we will match the two colors
locally to minimize the total cost $Z$. Short descriptions of the
protocol will give predictions for the dual variables of this
matching problem. We first choose the host so that the exceptional
sets for these predictions are small. We then fix the host and
choose the edge colors.

On $[n]$ select each $k$-set independently with probability
$p=c n^{2-k}$ for a sufficiently small constant $c>0$ depending on
$k$. Delete every selected set sharing at least two vertices with
another selected set. The initial count has mean
$\mu=p\binom nk=\Theta_k(n^2)$ and variance at most $\mu$.
Conditional on a set being selected, its deletion probability is
at most $p\binom{k}{2}n^{k-2}\le1/16$ by a union bound over other
sets containing one of its pairs. Thus the expected deletion count
is at most $\mu/16$. The initial count is at least $\mu/2$ with
probability $1-o(1)$ by Chebyshev's inequality. By Markov's
inequality the probability of at least $\mu/4$ deletions is at most
$1/4$. In particular, at least $\mu/4$ edges survive with probability
at least $1/2$ for large $n$.
For any fixed family $Q$ of $k$-sets and integer $u\ge1$,
\begin{equation}\label{eq:bin}
        \Pr[|Q\cap H|\ge u]\le(\mathrm e p|Q|/u)^u
\end{equation}
by summing over the $u$-subsets that would have to be selected.
Here $Q\cap H$ denotes the members of $Q$ surviving in the host.
We will apply this estimate to every description of a family that
can be decoded without knowing the host.

To specify the record, consider any protocol satisfying
\eqref{eq:baseline} and $w\le\delta n^2/4$. Put $\tau=wz/n^2$ and
take all powers of two $b$ in the range
\[
                \max\{1,\tau\}\le b\le\delta z/2 .
\]
It contains a power of two for large $n$, since $\tau\le\delta z/4$.
For each $b$ let $s$ be
largest with $a_s b\le\delta z/2$. Keep the root and, for
$1\le j\le s$, keep a child $v$ of a kept node at message level
$j-1$ if
\[
                   w_v>w\,2^{-a_j b}.
\]
Call the other children of these parents boundary nodes and stop
on their branches. By~\eqref{eq:mass} the sum of weights at level
$j$ is at most $w$, so at most $2^{a_j b}\le n^{\delta/2}$ nodes
are kept there. Every kept node is internal in the original
protocol, since it has positive $w_v$. The kept nodes at level $s$
are called terminals of this record.
If an intersecting pair $(e,f)$ reaches such a terminal $v$ with
$e\cup f\subseteq W_v$, then
\begin{equation}\label{eq:cheap}
                         Z(e,f)\le 4b/\delta .
\end{equation}
The sets $W_{v_j}$ are nested, so both inputs are contained in
each $W_{v_j}$ through level $s$. The weight thresholds then give
$\lambda_j<a_j b$ for those $j$, while later
$\lambda_j\le\log w\le 2z$ and $a_j>\delta z/(2b)$.

At a kept parent $u$ on level $j-1$ take $X$ to be its speaker.
Ignore children whose rectangles are all zero. The all-one
children, if any, are all boundary nodes and their union is a
single all-one rectangle, because the nonspeaker's family is
unchanged. We merge them only for purposes of this record. Initialize
$P_u$ with the graph of Lemma~\ref{lem:local} for this union,
or with the empty graph if there is no such child. This costs
$O_k(z)$ bits. For each remaining boundary child $v$ use the graph
$G_v$ from the lemma with the same $X$. Put
\[
 T_j=\frac zb\,2^{(a_{j-1}+j^2/(2\alpha))b}.
\]
As long as a graph $G_v$ adds more than $T_jw_v$ new pairs to $P_u$,
record its description and add all its pairs. The sum of the $w_v$
so recorded at $u$ is at most $n^2/T_j$, since each addition
introduces more than $T_jw_v$ of the at most $\binom n2$ available
pairs. At the end,
\begin{equation}\label{eq:residual}
 D_v=G_v\setminus P_u,\qquad |E(D_v)|\le T_jw_v
\end{equation}
for all boundary children with $w_v>0$, where the difference removes
edges only. Write $Q_b$ for the union of the families of $k$-cliques
in these residual graphs, over all parents and levels of this record.

Store the kept tree, speakers, sets $W_u$, root vertex types and all
data for the graphs $P_u$. Reserve space for a table of at most
$2n^{2-\delta}$ integers of absolute value at most $\lceil2z\rceil$
at each terminal. We specify these tables below. The entire record
takes at most
\begin{equation}\label{eq:record}
 K_b=\left\lceil C_k\bigl(n^{2-\delta/2} z^2
                 +n^2 b\,2^{-b/(2\alpha)}\bigr)\right\rceil
\end{equation}
bits. Indeed $s=O_k(\log z)$ because $a_j=\Theta_k(\alpha^j)$
and $b\ge1$. Thus the kept tree has $O_k(n^{\delta/2}\log z)$
nodes. Each table uses $O(n^{2-\delta}\log z)$ bits, and the
first term covers these tables as well as the tree, its mixed sets,
and the graphs from merged all-one rectangles. The additional graph
descriptions at all levels take at most
\[
 O_k\left(\sum_{j=1}^s 2^{a_{j-1}b}\frac{n^2 z}{T_j}\right)
   =O_k\left(n^2 b\sum_{j\ge1} 2^{-j^2 b/(2\alpha)}\right)
   =O_k\bigl(n^2 b\,2^{-b/(2\alpha)}\bigr)
\]
bits. Counts, indices and lengths take $O(z)$ bits each and fit in
these estimates. None of the omitted local input rules is needed.

\subsection{Controlling the exceptional edges at all scales}
We claim that with high probability in the host selection,
simultaneously for the records arising from every protocol as above,
\begin{equation}\label{eq:exceptions}
                 \sum_b b\,|Q_b\cap H|=O_{k,\delta}(n^2+wz).
\end{equation}
The factor $b$ will pay for a failed prediction at scale $b$.
A separate estimate on $Q_b$ at each scale without regard to the
individual child sizes would lose a factor in this sum.

At fixed $b,j$, group the positive-weight boundary children at level
$j$ by the power of two $t$ satisfying
\[
                  t\le\frac{\log(w/w_v)}{a_j}<2t.
\]
Since $v$ is a boundary node, $\log(w/w_v)\ge a_j b$. Both $b$
and $t$ are powers of two, so $t\ge b$. Also,
$j^2t\le a_jt\le\log(w/w_v)\le2z$, using $w_v\ge1$ and
$w\le n^2$. Write $S_{bjt}$ for the sum of $w_v$
in this group and $Q_{bjt}$ for its union of residual clique families.
A graph with $h$ edges contains at most $(2h)^{k/2}$ cliques of size
$k$ (see also~\cite{AlonSubgraphs}). Each clique gives a closed walk
of length $k$ on its vertices,
and for adjacency eigenvalues $\xi_i$ the number of such walks is at
most $\sum_i|\xi_i|^k\le(\sum_i\xi_i^2)^{k/2}=(2h)^{k/2}$.
Using~\eqref{eq:residual} and $w_v\le w2^{-a_jt}\le (b/z)n^2 2^{-a_jt}$
gives
\begin{align*}
 p|Q_{bjt}|
 &\le p\sum_{v\text{ in group}} (2T_jw_v)^{k/2}\\
 &\le C_k S_{bjt}\frac zb\,
     2^{-\frac{k-2}{2}\left(a_j(t-b)+j^2 b/2\right)}\\
 &\le C'_k S_{bjt}\frac{z}{j^2t}\,2^{-\gamma_k j^2t}
\end{align*}
for a constant $\gamma_k>0$. For the second line, factor out one
$w_v$ for the sum and insert the upper bound on $w_v^{(k-2)/2}$.
The identity $\alpha a_{j-1}=a_j-j^2$ then gives the displayed
exponent. For the last line use $t\ge b$ and $a_j\ge j^2$, so the
parenthesis is at least $j^2t/2$. Since $1\le b$, the factor $j^2t/b$
is absorbed by half the exponential decay. This step uses $k>2$.

For a nonempty group, append its graph descriptions and parent
indices to the record at scale $b$. The decoder can ignore the
terminal tables. It recovers the pair graphs and their residual
clique family $Q_{bjt}$ without access to the selected host or
the coloring. For fixed $b,j,t,S_{bjt}$, these descriptions take
at most $K_b+C''_k S_{bjt}z$ bits, including delimiters and padding.
In~\eqref{eq:bin} take
\[
          u=\left\lceil C\,\frac{K_b+S_{bjt}z}{j^2t}\right\rceil .
\]
For $C$ sufficiently large, $\mathrm e p|Q_{bjt}|/u\le
2^{-\gamma_k j^2t}$. The failure probability for each such
description is at most $2^{-\gamma_k C(K_b+S_{bjt}z)}$.
We sum only over strings whose decoded family satisfies the
displayed bound on $p|Q_{bjt}|$. This condition depends on the
string and the fixed parameters. There are at most
$2^{K_b+C''_k S_{bjt}z+1}$ strings for each tuple of parameters and
only polynomially many tuples, since $j^2t\le2z$ and
$S_{bjt}\le w\le n^2$. With $C$ sufficiently large, the failure
probability summed over strings for one tuple is
$2^{-\Omega_k(K_b+S_{bjt}z)}$. This absorbs the polynomial
factor, since $K_b/\log n$ tends to infinity. Thus with high probability
\[
           |Q_{bjt}\cap H|\le C\,\frac{K_b+S_{bjt}z}{j^2t}
\]
for every group. The conclusion holds even for records chosen after
seeing the host.

To sum the $K_b$ terms, use $\sum_{t\ge b} b/t\le2$ over dyadic
$t$, $\sum_j j^{-2}<\infty$ and $\sum_b K_b=O_{k,\delta}(n^2)$
from~\eqref{eq:record}. For the other terms fix a node $v$ at level
$j$ with $w_v>0$. Its value of $t$ is independent of $b$ whenever
it is a boundary node. Hence its total charge over scales is at most
\[
                     \frac{Cw_v z}{j^2}\sum_{b\le t} b/t
                       \le \frac{2Cw_v z}{j^2}.
\]
The sum of $w_v$ on that level is at most $w$ by~\eqref{eq:mass}.
Summing over levels proves~\eqref{eq:exceptions}.

\subsection{Matching incident edges}
Fix a host with $m=\Theta_k(n^2)$ satisfying~\eqref{eq:exceptions}.
Such hosts exist because the edge count condition has probability
at least $1/2$ and~\eqref{eq:exceptions} holds with probability
tending to one. On this host give each edge an independent fair
color. We will use the following elementary tail bound
for independent uniform signs $\sigma_e$ and fixed real numbers $y_e$,
with $\sum_e y_e^2>0$.
\begin{equation}\label{eq:signs}
 \Pr\left[\left|\sum_e\sigma_e y_e\right|\ge h\right]
 \le 2\exp\left(-\frac{h^2}{2\sum_e y_e^2}\right)\qquad(h>0).
\end{equation}
Indeed $\mathbb E\exp(u\sigma_e y_e)=\cosh(uy_e)\le\exp(u^2y_e^2/2)$
by the power series. Multiply, apply Markov's inequality with
$u=h/\sum_e y_e^2$, and repeat with reversed signs.

\paragraph{Many disjoint choices of partners.}
Take the least power of two $q\ge n^{1-\delta}$. At each vertex $x$,
assign distinct points $(a,b')$ of $\mathbb F_q^2$ to the incident
edges in a fixed order, independently of the colors. This is possible
because linearity gives degree at most $n$ and $q^2\ge n$.
For each slope $\theta\in\mathbb F_q$ divide the edges through $x$
into bins by the value $b'-\theta a$. Two distinct edges through $x$
are in the same bin for at most one slope.

Within each bin pad the smaller color class with dummy entries to
make the two sizes equal. The difference in the class sizes is a
sum of $d$ independent signs for a bin of size $d$ before padding.
By~\eqref{eq:signs} and a union bound over the $nq^2$ bins across
all slopes, every bin has imbalance $O(\sqrt{dz})$ with high
probability. There are $nq$ bins for a fixed slope and their sizes
sum to $km$, counting each edge once at every incident vertex.
Thus Cauchy--Schwarz bounds the number of dummies for one slope by
\[
        O\bigl(\sqrt{nq\,kmz}\bigr)=O_k(n^{2-\delta/2}\sqrt z).
\]
For each slope we will take a perfect matching within each padded bin
and discard dummy pairs. The resulting sets $\mathcal M$ have the
claimed coverage and are disjoint across slopes. In fact a real
pair has only one shared vertex by linearity, and at that vertex
its two edges lie in the same bin for at most one slope.

Fix one slope. If $w>\delta n^2/4$, any matchings give the first
bound of~\eqref{eq:transport}, since there are at most $m^2$ reachable
leaves and $Z\le\log w\le4z$. In the remaining case assign each real
pair cost $Z$ and each dummy pair cost zero. Minimize total cost in
each bin. The following elementary dual description explains the
role of the numerical predictors.

\paragraph{Dual variables.}
We use the following elementary form of assignment
duality~\cite{Kuhn}.
In each nonempty padded bin index the rows and columns so a minimum
assignment is the diagonal of its cost matrix $(C_{ij})$. Give the
arc $i\to j$ weight $C_{ji}-C_{ii}$. A negative cycle would improve
the assignment by matching each column on the cycle to the successor
row. Add a source with arcs of weight zero to all indices. Since
there is no negative cycle, the shortest-path distances $h_i$ are
finite and satisfy $h_j-h_i\le C_{ji}-C_{ii}\le2z$. Set
$u_i=h_i-\min_l h_l$ and $v_i=C_{ii}-u_i$. The distance bound
from a minimizing index gives $0\le u_i\le2z$, and
$0\le C_{ii}\le2z$ gives $|v_i|\le2z$. Consequently
\[
 |u_i|,|v_i|\le2z,\qquad u_j+v_i\le C_{ji},\qquad
 \sum_i(u_i+v_i)=\sum_i C_{ii}.
\]
For real incidences write the variables as $u_{e,x}$ for red edges
and $v_{f,x}$ for blue edges. The sum of the absolute values on
dummies is $O_k(n^{2-\delta/2}z^{3/2})=o(m)$.

\paragraph{Predicting the variables.}
At each terminal of the record at scale $b$, store for each vertex
$x$ and each bin there the floor of the largest $u_{e,x}$ among
possible red inputs in that bin wholly contained in the terminal
mixed set. Use $-R$ for an empty list, with $R=\lceil 2z\rceil$.
These $nq$ entries fit in the table in~\eqref{eq:record}.
For every possible blue input $f$ in that bin also wholly contained
in the mixed set, this entry is at most $-v_{f,x}+4b/\delta$.
Indeed, any red edge $e$ in the list and this blue edge $f$ share
$x$ and reach the terminal together by the rectangle property.
The dual inequality and~\eqref{eq:cheap} therefore apply. For an
empty list the bound follows from $v_{f,x}\le R$.

Given the record, the uncolored host and the slope, compute a value
$F_b(e,x)$ at the root for each incidence $(e,x)$. If $e$ has an
unmixed vertex at the root, its recorded type gives the color, so
return $R$ for red and $-R$ for blue. Otherwise use the following
recursion at kept nodes $u$ with $e\subseteq W_u$, starting from
the terminals. At a terminal take the entry for $x$ and the bin
of $e$ there. At an Alice node return $R$ if $e$ contains a pair
of $P_u$, and otherwise take the maximum of the child values.
At a Bob node return $-R$ if $e$ contains a pair of $P_u$, and
otherwise take the minimum. Only kept children $v$ satisfying
$e\subseteq W_v$ enter these extrema. Use $-R$ for an empty maximum
and $R$ for an empty minimum.

Put $C_0=4/\delta$. For every incidence outside the exceptional
edges $Q_b$ the root values satisfy
\begin{equation}\label{eq:approx}
 F_b(e,x)\ge u_{e,x}-C_0 b\quad(e\text{ red}),\qquad
 F_b(f,x)\le -v_{f,x}+C_0 b\quad(f\text{ blue}).
\end{equation}
Work upwards, proving the inequality for each actual input that
is possible at the current node and is contained in its mixed set.
At a terminal the floor in the table reduces the red maximum by
at most one. The blue bound follows from the dual inequality as
above. At an internal node a nonspeaker input stays possible at
every child and contains no pair of $P_u$ by Lemma~\ref{lem:local}.
Each eligible child therefore satisfies the required bound, as
does the extremum, including its default value.

A speaker input $e$ remains wholly contained in the mixed set at
the child $v$ it actually takes, since the nonspeaker's family
is unchanged. This child cannot be all zero. If $v$ is kept, its
value is available to the speaker's extremum unless a pair in
$P_u$ already gives the favorable extreme. If $v$ is all one,
the graph of the merged rectangle contains all pairs of $e$. If
$v$ is a boundary node with both outputs, $e$ is a clique of
$G_v$. It contains a pair in $P_u$, because otherwise it would
be a clique in $D_v$ and would belong to $Q_b$. Thus in either
boundary case the recursion returns the favorable extreme. This
proves~\eqref{eq:approx}.

\paragraph{Combining the scales.}
Let $b_0,b_1$ denote the smallest and largest scales. Starting with
$F^*_{2b_1}=0$, proceed in decreasing order, defining $F^*_b(e,x)$ by
clipping $F_b(e,x)$ to the interval
\[
            [F^*_{2b}(e,x)-2C_0b,\ F^*_{2b}(e,x)+2C_0b].
\]
Write $\sigma_e=1$ for red and $-1$ for blue, and let
$y_{e,x}$ denote $u_{e,x}$ on red incidences and $v_{e,x}$ on blue.
We claim
\begin{equation}\label{eq:clipped}
 y_{e,x}-\sigma_e F^*_b(e,x)
       \le C_0 b +4C_0\sum_{t\ge b}t\,\1_{\{e\in Q_t\}},
\end{equation}
where $t$ runs over the scales. At $2b_1$ the sum is empty and the
initial estimate follows from $2b_1>\delta z/2$. If $e\notin Q_b$,
the new left side is at most the larger of $C_0b$ and the preceding
left side minus $2C_0b$, by~\eqref{eq:approx}. If $e\in Q_b$,
it increases by at most $2C_0b$. These two facts give the induction.

It remains to bound the signed sum of the clipped values. For any
fixed sequence of records from $b_1$ down through $b$ and any fixed
slope, the coefficients
\[
              Y_e=\sum_{x\in e} (F^*_b(e,x)-F^*_{2b}(e,x))
\]
are deterministic functions of the host, the specified records,
and the slope. They satisfy $|Y_e|\le2kC_0b$. Discard invalid
records, or decode them using a fixed default with the same bound.
Put $K_b^*=\sum_{t\ge b}K_t$, summing over the chosen scales.
For a fixed range, pad the records to their length bounds. There
are then at most $2^{K_b^*}$ choices. By~\eqref{eq:signs} and a union
bound over these choices, with high probability
\[
                 \left|\sum_e \sigma_e Y_e\right|
                      \le C_{k,\delta}\, b\sqrt{mK_b^*}
\]
for every record sequence, slope and range. Indeed, increasing the
constant makes the failure probability per sequence at most
$2^{-2K_b^*}$, which also absorbs the polynomially many parameters.
This uniformity permits use of the actual records chosen from the
coloring and the minimum assignments.

The sum of these bounds over $b$ is $O_{k,\delta}(m)$, since
\[
 \sum_b b\sqrt{K_b^*}
 \le \sum_t \sqrt{K_t}\sum_{b\le t}b
 \le 2\sum_t t\sqrt{K_t}
 = O_k\left(n^{1-\delta/4}z^2+
            n\sum_{t\ge1} t^{3/2}2^{-t/(4\alpha)}\right)
 = O_{k,\delta}(n).
\]
In the last sum we may include all positive integers.
Telescope the increments to $F^*_{b_0}$ and sum~\eqref{eq:clipped}
over real incidences. By~\eqref{eq:exceptions} and
$b_0\le 2\max\{1,\tau\}$, this gives
\[
 \sum_{e}\sum_{x\in e} y_{e,x}
 \le O_{k,\delta}\left(m+mb_0+\sum_b b\,|Q_b\cap H|\right)
 = O_{k,\delta}(wz),
\]
where the last step uses~\eqref{eq:baseline}. Adding the dummy
variables changes the sum by $o(m)$. The dual identity proves the
first bound in~\eqref{eq:transport}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:prefix}]
The host estimate, reconstruction bound, imbalance bounds and signed
estimates hold together with the stated probabilities. We impose
them for both the given $\delta$ and $\delta=1/2$ by a finite
intersection, so Theorem~\ref{thm:rounds} retains constants depending
only on $k$.
At $v_j$ there are at most $2^{D-B_j}$ leaves by prefix-freeness.
In particular $\max\{1,w_{v_j}\}\le 2^{D-B_j}$. The definition of
$\lambda_j$ gives
$\lambda_j\ge\log(w/\max\{1,w_{v_j}\})$, so
$B_j\le D-\log w+\lambda_j$. Since $|\mathcal M|=\Theta_k(n^2)$,
the first estimate of~\eqref{eq:transport} gives
\[
 \mathbb E_{\mathcal M}\max_j B_j/a_j
 \le \log(2^D/w)+O_{k,\delta}(wz/n^2)
 = O_{k,\delta}(2^D z/n^2)
\]
by~\eqref{eq:baseline} and $w\le2^D$. This proves the second estimate.
\end{proof}

\subsection{Why the prefix bounds alone do not settle the bit cost}
We construct a host and coloring together, as in
Subsection~\ref{sec:layers}. An alternating protocol on this host
attains the graph bound while satisfying the matching and prefix
estimates of Theorem~\ref{thm:prefix}.

\begin{prop}\label{prop:layer-prefix}
For fixed $k\ge3$ and arbitrarily large $n$ there are dense colored
linear hosts admitting a protocol of depth $2z-\log z+O_k(1)$
with $w=\Theta_k(n^2/z)$. It begins with $\Theta_k(\log z)$
alternating one-bit messages. For each fixed $0<\delta\le1/2$,
the construction has the disjoint matchings of
Theorem~\ref{thm:prefix} for all sufficiently large $n$ in its
sequence, with $Z=O_k(1)$ on every matched pair.
\end{prop}
\begin{proof}
Use the layers of Subsection~\ref{sec:layers}, with one change to
the coefficients. Set $r=k-1$ and choose a positive integer $a$
with $2^a>\binom r2$. Take $q=2^{ah}$, with $h$ tending to infinity.
Assign a distinct nonzero $c_{ij}=c_{ji}\in\mathbb F_{2^a}$ to
each unordered pair of layers. In layer $i$ use $x+c_{ij}y$ in
the coordinate set shared with layer $j$. Within each layer the
coefficients remain distinct and nonzero, so the linearity proof
is unchanged. Use independent uniform masks as before.

Let $\ell$ be the least positive multiple of $a$ with $\alpha^\ell
\ge z$. Since $n=r(r+1)q$, we have $\ell=\Theta_k(\log z)$ and
$\ell/a\le h$ for sufficiently large $h$. Choose an
$\mathbb F_{2^a}$-subspace $U\le \mathbb F_q$ of codimension
$\ell/a$. Then $|U|=q'=q/2^\ell$ and the $2^\ell$ cosets can be
named by $\ell$ bits. Write $[x]$ for the name of $x+U$.

For inputs $(i,x,y)$ and $(j,x',y')$, Alice and Bob first alternate
bits of $[x]$ and $[y']$. They then exchange layer indices and report
whether $[x]=[x']$ and $[y]=[y']$. If the layers differ, only
the shared $Z$-coordinate needs comparing. If the layers agree,
a failed coset equality rules out the corresponding vertex
equality in $X_i$ or $Y_i$. Hence if either equality fails at most
one comparison remains. Each of these cases costs at most
$\log q+1$ further bits. Otherwise both coordinates are restricted
to the two announced cosets in the common layer, and they use
Lemma~\ref{code} on that $q'\times q'$ submask. The total cost
in this case is at most
\[
       2\ell+O_k(1)+2\log q'-\log\log q'=2z-\log z+O_k(1).
\]
The other cases fit since $\ell=O_k(\log z)$.

Fix a common layer for the lower-bound argument. For each choice
of announced cosets, restrict both players to cells of that layer
with those two cosets. The resulting subproblem below the completed
opening is a uniform $q'\times q'$ mask. There are $2^{2\ell}$
choices, so the explicit error bound in Proposition~\ref{counting}
gives $L(B_P)=\Omega(q'^2/\log q')$ for all these submasks with
high probability. In particular every completed opening is
reachable. Restricting the continuation to a submask cannot increase
either output leaf count. By the run replacement in
Lemma~\ref{lem:local}, the smaller count of the restricted
continuation is at least one fifth of the minimum total leaf
count of the subproblem. Hence $w_v=\Omega(q'^2/\log q)$ at every
completed opening.

After $j\le2\ell$ opening bits, the $2^{2\ell-j}$ completed
openings extending the current one have disjoint subtrees.
By~\eqref{eq:mass}, their weights sum to at most $w_{v_j}$.
This gives $w_{v_j}=\Omega_k(q^2 2^{-j}/\log q)$, including
$j=0$ at the root. Since $w\le2^D=O_k(n^2/z)$, it follows that
$w=\Theta_k(n^2/z)$ and $\log(w/w_{v_j})\le j+O_k(1)$ during
the opening. The root lower bound on $w$ also gives the matching
depth lower bound for this protocol via $D\ge\log w$.

At a vertex in $X_i$ or $Z_{ij}$, group incident edges by $[y]$.
At a vertex in $Y_i$, group them by $[x]$. In each case, a vertex
and a group determine both cosets. For $Z_{ij}$ this follows because
fixing $x+c_{ij}y$ and $y+U$ fixes $x+U$ in either layer, using
$c_{ij}U=U$ and the symmetric coefficient. Each such bin has
$q'$ candidate cells per color before the masks are sampled.
The count in a specified bin and color is $\operatorname{Bin}(q',1/2)$.
By~\eqref{eq:signs} and a union bound over at most $2n2^\ell$
counts, all are $q'/2+O(\sqrt{q'z})$ with high probability.

Choose masks on the intersection of this event and the submask
event above. A red--blue pair in a common bin agrees on both
cosets. For each vertex of either input there is an opposite-color
edge in its bin with those same cosets. Such edges remain possible
throughout the opening, so $e\cup f\subseteq W_{v_j}$ for
$j\le2\ell$. The weight bound gives $\lambda_j\le j+O_k(1)$
during the opening. For $j>2\ell$ we have $\lambda_j\le\log w\le2z$
for large $n$, and $a_j\ge\alpha^{2\ell}$ with $\alpha^\ell\ge z$.
Together these bounds give $Z=O_k(1)$. The bit cost on this pair
satisfies $B_j=j$ during the opening and $B_j\le D$ afterwards,
so $\max_j B_j/a_j=O_k(1)$ as well.

In each bin, cyclically order the larger class and match the
smaller class into it. Shifting this injection around the cycle
gives a matching for each shift, and no pair repeats. Every bin
supports at least a constant times $q'$ shifts. Combining the
same shift index across bins therefore gives $\Omega(q')$ disjoint
matchings, more than $n^{1-\delta}$ for large $n$ since $2^\ell$
is polynomial in $z$. Each matching leaves at most
$O(n2^\ell\sqrt{q'z})=O_k(n^{3/2}2^{\ell/2}\sqrt z)$ incidences
unmatched. This is $O_k(n^{2-\delta/2}\sqrt z)$ for every
$0<\delta\le1/2$. Linearity prevents repetition across vertices.
Each matching consequently has $\Theta_k(n^2)$ pairs. Together
with $w=\Theta_k(n^2/z)$ and the bounds on $Z$ and $B_j/a_j$,
this gives both estimates in~\eqref{eq:transport}.
\end{proof}

\section{Affine hosts}
\label{sec:affine-all}

Fix $k\ge3$. Let $q$ be a prime power and let $a_1,\ldots,a_k$ be distinct elements
of $\mathbb F_q$. On the $n=kq$ vertices of $[k]\times\mathbb F_q$ take the
$q^2$ edges
\[
 E(x,y)=\{(i,x+a_i y):i\in[k]\},\qquad (x,y)\in\mathbb F_q^2 .
\]
Two vertices in different parts determine the parameters $x,y$ uniquely,
since the difference of their slopes is nonzero. Each vertex belongs to
$q$ edges, one for each choice of $y$. Thus the host is linear and its
edges form a transversal design. This is the degree-one
polynomial evaluation construction of transversal designs from
Reed--Solomon codes~\cite[slides~29--31]{StinsonTD}.
Write $\pi_i(x,y)=x+a_i y$ for the label in part $i$.

We first construct a protocol for every coloring. It gives a
separation between two and four transmissions on the same randomly
colored host. For prime-field slopes, we then use affine square
covers to obtain a sharper upper bound and prove a matching lower
bound for protocols with a bounded intermediate reply.

\subsection{A saving for every coloring}\label{sec:affine-every}
\begin{theorem}\label{thm:affine-all}
For every red-blue coloring $H$ of this affine family, uniformly in
the choice of the $a_i$,
\[
 D(B_H)\le 2\log q-\frac{\log\log q}{k-1}+O_k(1),
 \qquad
 L(B_H)=O_k\!\left(\frac{q^2}{(\log q)^{1/(k-1)}}\right).
\]
\end{theorem}
\begin{proof}
We may assume that $q$ is sufficiently large in terms of $k$ and that
both colors occur. We construct a grid of parameter pairs indexed by
$k$ binary strings. The label in part $i$ will determine every string
except the $i$th. On suitable all-red subgrids, a short exchange will
tell Alice which string she can omit.

\paragraph{The grid.}
Put $r=\lfloor(\log q)/(4k)\rfloor$. For
$z=(z_1,\ldots,z_k)\in(\{0,1\}^r)^k$ and $b\in\mathbb F_q^2$, set
\[
 P_b(z)=b+\sum_{j=1}^k\sum_{h=1}^r z_{jh}u_{jh}(-a_j,1).
\]
Here $z_{jh}$ is bit $h$ of $z_j$, viewed in $\mathbb F_q$.
We choose the scalars $u_{jh}$ so that, for every translate $b$,
the functions $f_i=\pi_i\circ P_b$ have the following properties.
\begin{enumerate}
\item[(i)] $f_i(z)=f_i(w)$ if and only if $z_j=w_j$ for all $j\ne i$.
\item[(ii)] For distinct $i,i',j$, if $f_i(z),f_{i'}(w),f_j(v)$ are
the respective labels of a single affine edge, then $z_j=w_j$.
\end{enumerate}
To see this, choose the scalars independently and uniformly in
$\mathbb F_q$. Each $f_i$ ignores $z_i$, while a disagreement in
a string $z_j$ with $j\ne i$ gives a nonzero coefficient
$(a_i-a_j)(z_{jh}-w_{jh})$ in $f_i(z)-f_i(w)$ for some $h$.
For (ii), the three labels must satisfy
\[
 (a_{i'}-a_j) f_i(z)+(a_j-a_i) f_{i'}(w)
       +(a_i-a_{i'}) f_j(v)=0 .
\]
The coefficient of $u_{jh}$ on the left is
$(a_{i'}-a_j)(a_i-a_j)(z_{jh}-w_{jh})$.
In each case the translation terms cancel. A violation would therefore
require a nonzero linear form in the scalars to vanish, an event of
probability $1/q$. There are at most $k2^{2kr}+k^3 2^{3kr}<q$ equations
to consider, so a choice with both properties exists. In particular
$P_b$ is injective by (i) applied to two parts.

\paragraph{Communication on a red box.}
Suppose Alice's parameters lie in $P_b(A_1\times\cdots\times A_k)$,
where each $A_j$ consists of $t$ strings and the whole box is red.
Both players know the box. Bob announces with $k$ bits the set $S$ of
parts in which his label occurs in some edge of the box. For each
$i\in S$, his label prescribes one string in each coordinate other
than $i$, by (i). Alice and Bob meet in part $i$ exactly when her
strings match all those prescribed strings.

For two distinct candidates $i,i'\in S$, the prescriptions must
disagree on some index outside $S$. Indeed, on each
$j\in S\setminus\{i,i'\}$ they agree by (ii), applied to the three
labels of Bob's edge using a tuple in the box for each label. If the
two prescriptions also agreed outside $S$, they would agree wherever
both prescribe a string. Together they would specify a tuple in the
box whose edge has Bob's labels in parts $i$ and $i'$. Those two
labels determine Bob's blue edge, whereas the box is all red.

If $S$ is empty the answer is zero. Otherwise Alice sends the indices
of her strings in $A_j$ for $j\notin S$. At most one candidate survives.
Bob names it or reports that none survives, in which case the answer
is zero. For a surviving $i$, Alice sends the indices for
$j\in S\setminus\{i\}$ and Bob returns the answer bit.
Alice sends at most $k-1$ indices, each in $\lceil\log t\rceil$ bits.
Together with the announcements and answer, the cost within a box
is at most $(k-1)\log t+O_k(1)$ bits.

\paragraph{Finding the boxes.}
The scale $(\log N)^{1/(k-1)}$ for the side of a complete box in a
dense $k$-partite product with parts of size $N$ is classical.
See Erd\H{o}s~\cite{ErdosBox} and Nikiforov~\cite[Theorem~3]{NikiforovBox}.
We give the density-dependent estimate needed for the successive
removal of boxes. The preceding grid makes these boxes useful for
communication on the affine host.
Let $0\le l<\lceil\log r\rceil$. If a set of remaining red parameter
pairs has density at least $2^{-(l+1)}$ in $\mathbb F_q^2$, it contains
a box of the preceding form with
\[
 t=t_l=\left\lfloor\left(\frac{r}{2(l+2)}\right)^{1/(k-1)}
       \right\rfloor .
\]
Indeed, averaging over $b$ gives a translate whose grid has at least
this density of remaining pairs. We have $t\ge2$ for all the indicated
$l$ once $q$ is large enough.

In a product of string sets with density $\delta$ of allowed tuples,
sample $t$ strings independently and uniformly with replacement in
the first coordinate. The expected fraction of tuples in the other
coordinates that work with all $t$ choices is at least $\delta^t$.
This follows by averaging the $t$th power of the fraction of allowable
first strings for each such tuple and using convexity.
The chance of a repeated string is at most $t^2/2^r$, since the
coordinate being sampled still has $2^r$ choices. Setting the retained
fraction to zero on outcomes with repeats reduces its expectation
by at most $t^2/2^r$. Thus some choice of $t$ distinct
strings retains density at least $\delta^t/2$ whenever
$t^2/2^r\le\delta^t/2$.

Apply this step to the first $k-1$ coordinates in turn, retaining
only the common allowable tuples at each step. After $a$ steps the
negative logarithm of the retained density is at most
\[
 (l+1)t^a+\sum_{j=0}^{a-1} t^j\le(l+2)t^a .
\]
This induction is valid because at every step
$\delta^t\ge 2^{-(l+2)t^{k-1}}\ge 2^{-r/2}$, which dominates
$2t^2/2^r$. At least $2^{r/2}\ge t$ choices remain in the final
coordinate, as required.

\paragraph{Total cost.}
At stage $l=0,\ldots,\lceil\log r\rceil-1$, repeatedly remove boxes
of side $t_l$ until the remaining density is below $2^{-(l+1)}$.
Take any leftover red pairs as singletons. Give each box of side $t$
weight $t^{k-1}$ and each singleton weight one. Stage $l$ begins with
at most $2^{-l}q^2$ pairs, and each box removes $t_l^k$ of them.
Hence the total weight satisfies
\[
 W\le q^2\left(\sum_{l=0}^{\lceil\log r\rceil-1}
          \frac{2^{-l}}{t_l}+\frac1r\right)
   =O_k\!\left(\frac{q^2}{r^{1/(k-1)}}\right),
\]
since $\sum_{l\ge0}2^{-l}(l+2)^{1/(k-1)}$ converges.
Alice first identifies her box of weight $w$ using the prefix code
of Lemma~\ref{code}, with length $\lceil\log(W/w)\rceil$.
The remaining cost is at most $\log w+O_k(1)$. For a singleton it suffices
for Bob to return the answer bit. The resulting protocol has depth at
most $\log W+O_k(1)$ and uses at most six messages including the answer.
A binary protocol of this depth has at most $2^{\log W+O_k(1)}$ leaves.
\end{proof}

\paragraph{One reply before the answer.}
Write $\mathrm{ABA}$ for the message order in which Alice, Bob and
Alice each send one message, in that order, and Bob then sends the
answer bit. Let $D_{\rm ABA}(B_H)$ be the minimum worst-case total bit
cost in this order, including the answer bit. We allow a message with
just one possible value to be empty. At
each turn the possible messages are prefix-free given the preceding
transcript, so their boundaries are determined by the bits sent.
In the same affine family,
\[
 D_{\rm ABA}(B_H)\le 2\log q-\frac{\log\log q}{k-1}
                       +O_k(\log\log\log q).
\]
Alice again sends the codeword for her box. For a singleton the next
two messages may be empty. For a larger box, in addition to $S$, Bob sends
one test for each unordered pair of candidates $i<i'$ in $S$.
Encode each index in $A_j$ by $\lceil\log t\rceil$ bits.
The test specifies a bit position in the indices outside $S$ at which
the two prescriptions differ, and the prescribed bit for $i$ there.
Such a position exists by the disagreement proved above.
Each test eliminates one of its two candidates according to Alice's
bit at that position. No true match can be eliminated, and at most
one candidate survives all tests. Alice reports no survivor or names
the survivor $i$ and sends all indices except the one in part $i$.
Bob can now check the match and return the answer.
The positions use fixed-length indices among at most
$k\lceil\log t\rceil$ bits. The number of tests is determined by $S$,
and a fixed-length field for Alice's report determines how many
indices follow. Thus the extra cost is
$O_k(1+\log\lceil\log t\rceil)=O_k(\log\log\log q)$ bits, as claimed.

\subsection{Two versus four transmissions on the same host}\label{sec:two-four}
Write $D_r(B)$ for the minimum worst-case bit cost with at most $r$
transmissions in the model of Section~\ref{sec:rounds}. Either player
may speak first, and the answer counts as a transmission.

\begin{corollary}\label{cor:two-four}
Fix $k\ge3$ and choose any distinct slopes for the affine host of
Theorem~\ref{thm:affine-all}. Let $m_{\mathrm{red}}$ and $m_{\mathrm{blue}}$
be its color class sizes under independent fair coloring. With high probability
\begin{align*}
 D_2(B_H)&=1+\big\lceil\log\min\{m_{\mathrm{red}},m_{\mathrm{blue}}\}\big\rceil
         =2\log q+O_k(1),\\
 D_2(B_H)-D_4(B_H)&=\Theta_k(\log\log q).
\end{align*}
\end{corollary}
\begin{proof}
Each host vertex has degree $q$. A binomial tail bound and a union
bound over the $kq$ vertices give, with high probability, more than
$k$ incident edges of each color at every vertex. Concentration of
the number of red edges around $q^2/2$ gives at least $q^2/3$ edges
of each color with high probability. Work on both events.

For two distinct red edges $e,e'$, choose $v\in e\setminus e'$.
The blue edges through $v$ are pairwise disjoint away from $v$
by linearity. Since $e'$ has only $k$ vertices, one of these blue
edges misses $e'$ and meets $e$. This distinguishes the two rows.
Exchanging the colors proves that all columns are distinct as well.
Every row has a one because each vertex of its red edge lies in a
blue edge. It also has a zero because at most $kq<q^2/3$ blue edges
can touch that red edge for $q>3k$.
The same argument gives nonconstant columns.

Suppose Alice speaks first. For a fixed Alice input, a transcript
containing only Alice's messages is independent of Bob's input.
Since every row is nonconstant, Bob must speak second after each
reachable first message. If two red edges give the same first
message, then on every blue input they produce the same transcript
and hence the same output. Their rows would therefore be equal.
The first messages distinguish all
$m_{\mathrm{red}}$ red edges. By prefix-freeness their maximum length
is at least $\lceil\log m_{\mathrm{red}}\rceil$. After each first
message, both outputs are possible, so Bob's prefix-free reply has
length at least one bit. This gives the lower bound when Alice
starts. The column argument gives $1+\lceil\log m_{\mathrm{blue}}\rceil$
when Bob starts. For the upper bound the holder of an edge in the
smaller color class sends its index in fixed length, and the other
player returns the answer bit.

The four-transmission variant in Subsection~\ref{sec:affine-every} gives
\[
 D_4(B_H)\le 2\log q-\frac{\log\log q}{k-1}
                       +O_k(\log\log\log q).
\]
On the same host, Theorem~\ref{thm:linear} gives
$D_4(B_H)\ge D(B_H)\ge 2\log q-\log\log q-O_k(1)$ with high
probability. Together with the two-transmission bound this yields the
claimed order of the saving.
\end{proof}

\subsection{Random colorings and covers by squares}\label{sec:affine}
Now fix a prime $p\ge k$, take $q=p^m$ and require the distinct
slopes $a_1,\ldots,a_k$ to lie in $\mathbb F_p$. We identify
$\mathbb F_q$ with $\mathbb F_p^m$ as a vector space.
For an $\mathbb F_p$-subspace $U$, call
\[
 Q=(x+U)\times(y+U)
\]
a \emph{square} of side $s=|U|$ and weight $ks$. Its $s^2$ edges use
exactly the $ks$ vertices in the $k$ sets
$\{i\}\times(x+a_i y+U)$. We call these sets the shores of $Q$.

In random Cayley graphs, a large independent subspace can give a
coloring by its cosets~\cite[Proposition~4.5]{AlonCayley}. The colors in our
parameter space are independent at individual points, so translates
of an all-red square need not be red. We select many all-red squares
and use disjoint coordinate blocks to recover independence within
each new slice. The estimate for the total weight requires this
covering step in addition to the subspace count.

\begin{theorem}\label{thm:affine}
Color the edges independently red or blue with equal probabilities,
and denote the colored hypergraph by $H$. With probability tending to
one as $m\to\infty$, the minimum total weight of a cover of the red
points by all-red squares is
\[
 \Theta_{p,k}\!\left(\frac{q^2}{\sqrt{m\log m}}\right).
\]
On the same event,
\[
 D_{\rm ABA}(B_H)\le 2\log n-\tfrac12\log\log n
                   -\tfrac12\log\log\log n+O_{p,k}(1).
\]
\end{theorem}
\begin{proof}
If a blue edge met two shores of an all-red square, solving the two
coordinate equations modulo $U$ would put its parameter in the square.
Indeed the inverse matrix has entries in $\mathbb F_p$. Thus Bob's
edge meets at most one shore. Assign each red point to the first square
covering it in a fixed ordering. For a cover of weight $W$, Alice names
this square using the prefix code of Lemma~\ref{code}, with code length
$\lceil\log(W/(ks))\rceil$. Bob specifies the shore he meets or reports
that he meets none. In the former case Alice names her vertex in that
shore in $\lceil\log s\rceil$ bits, and Bob sends the answer.
If he meets none, Alice's message is empty and Bob sends zero.
This costs at most $\log W+O_k(1)$ bits for a nonempty cover.

\paragraph{A bound on the side length.}
There are at most $p^{(b+2)m}$ squares of side $p^b$, by specifying
$b$ spanning vectors and a translate. Each is all red with probability
$2^{-p^{2b}}$. For a sufficiently large constant $C_p$, we have
$p^{2b}\ge 2(b+2)m\log p$ whenever $p^{2b}\ge C_p m\log m$ and $m$
is large. To see this, check the least such $b$, which is
$O_p(\log m)$, and use that $p^{2b}/(b+2)$ increases with $b$.
For each such dimension the union bound contributes at most
$2^{-p^{2b}/2}$, so with high probability every all-red square has
area below $C_p m\log m$. There are at least $q^2/3$ red points with
high probability by Chebyshev's inequality. A square covers $s/k$
points per unit of weight. Summing over a cover, even if its squares
overlap, gives the lower bound on its total weight.

\paragraph{Covering in stages.}
We construct a random cover. At each stage we use new coordinates so
that the points still to be covered behave independently within each
slice used at that stage. Set
\[
 J=\left\lceil\tfrac12\log(m\log m)\right\rceil,\qquad
 v_j=\left\lfloor m/2^{j+2}\right\rfloor
 \quad(0\le j<J).
\]
Choose disjoint coordinate blocks of dimensions $v_j$ in $\mathbb F_p^m$,
with corresponding coordinate subspaces $V_j$. At least $m/2$
coordinates remain unused. At stage $j$ we use only squares with
$U\le V_j$. A slice at this stage is a coset of $V_j\times V_j$.

Call an uncovered red point \emph{active}, and write $\rho_j$ for the
probability that a given point is active before stage $j$. This probability
is the same for every point by translation invariance of the construction.
We use an independent coin for each candidate square at each stage,
and consult it only if the square is entirely active. Stage sizes,
skip decisions and coin biases depend on the unconditional $\rho_j$,
so they are fixed before sampling the colors and coins.
For $V=V_0+\cdots+V_{j-1}$, every square from an earlier stage lies
in one coset of $V\times V$. Consequently the activity at a point
before stage $j$ depends only on the colors and earlier coins in its
coset. Distinct points of a stage-$j$ slice lie in distinct such
cosets, because $V_j\cap V=\{0\}$. Their activity indicators are
therefore jointly independent.

We maintain $\rho_j\le 2^{-j-1}$, starting with $\rho_0=1/2$. If
$\rho_j\le 2^{-j-2}$, skip the stage. Otherwise put $v=v_j$ and
$\rho=\rho_j$. Choose an integer $b$ so that $s=p^b$ satisfies
\[
 s\asymp_p\sqrt{\frac{v\log v}{j+2}},
 \qquad (j+2)s^2\le \tfrac14 b v\log p.
\]
For instance take the largest power of $p$ at most
$\sqrt{v\log v/(32(j+2))}$. Uniformly in $j<J$ we have
$v\ge c_0\sqrt{m/\log m}$ for an absolute $c_0>0$ and $j+2=O(\log v)$, so
$b\log p\ge(\log v)/3$ for all sufficiently large $m$. Indeed,
$s\ge c_p\sqrt v$ for some $c_p>0$, since $j+2=O(\log v)$, while
$(j+2)s^2\le v\log v/32$ by the choice of $s$. In particular
$1\le b\le v$.

\paragraph{Squares through an active point.}
Condition on a fixed point being active. Let $X$ count the squares
through it with $\dim U=b$, $U\le V_j$, and every point active.
There is one square through the point for each of the $N$ possible
subspaces, so
\[
 \mu=\mathbb E X=N\rho^{s^2-1},
 \qquad N\ge p^{b(v-b)}.
\]
The lower bound counts graphs of linear maps from a fixed $b$-dimensional
subspace into a complement. Since $\rho>2^{-j-2}$, the choice of $s$
gives $\mu\ge p^{b(v-b)-bv/4}$.

We use an intersection count related to the second-moment argument
of Green~\cite[Section~8]{Green}. Two directions with intersection
dimension $i$ give squares with $p^{2i}$ common points. Conditional on
the fixed point being active, the two square events thus have joint
probability $\rho^{2(s^2-1)-(p^{2i}-1)}$. For $i=0$ their covariance
is zero. For $i\ge1$
there are at most $p^{(2b-i)v}$ ordered pairs of directions, by
specifying a basis of the intersection and extending it to a basis
of each direction. Consequently
\[
 \frac{\operatorname{Var}X}{\mu^2}
 \le \sum_{i=1}^b p^{2b^2-iv}\rho^{-(p^{2i}-1)}
 \le b p^{2b^2-3v/4}=o(1).
\]
Here $(j+2)p^{2i}\le iv\log p/4$ follows from the choice of $s$
and the increase of $p^{2i}/i$ for $i\ge1$. The estimate is uniform
over the stages because $b=O_p(\log v)$ and the smallest $v$ tends to
infinity.

\paragraph{Selecting the cover.}
Independently select each entirely active square of the chosen dimension
with probability $4/\mu$, which is less than one for large $m$. Use the
activity at the start of the stage for all selections, then mark the
union of the selected squares covered. The conditional probability that
an active point is missed is at most
\[
 \Pr(X<\mu/2)+(1-4/\mu)^{\mu/2}\le o(1)+e^{-2}<1/2.
\]
This proves the desired bound on $\rho_{j+1}$. The expected number of
selected squares through a point, conditional on its being active, is
four. Counting incidences and dividing by $s^2$ shows that the expected
weight added is $4k q^2\rho_j/s$.

After $J$ stages cover the remaining active points by singleton squares.
The expected singleton weight is $kq^2\rho_J$. At each non-skipped
stage, $v_j\asymp m2^{-j}$ and $\log v_j\asymp\log m$ uniformly in $j$.
Using these estimates and $\rho_j\le2^{-j-1}$, the expected total
weight is at most
\[
 O_{p,k}\!\left(\frac{q^2}{\sqrt{m\log m}}\right)
 \left(1+\sum_{j=0}^{J-1}2^{-j/2}\sqrt{j+2}\right)
 =O_{p,k}\!\left(\frac{q^2}{\sqrt{m\log m}}\right).
\]
Finally fix the unused coordinates of both parameters. This partitions
the parameter space into $M\ge p^m$ equal parts with independent
constructions. In each part take the cheaper of the constructed cover
and the cover by singleton squares. The weight per part is then at most
$kq^2/M$, so the total weight has variance at most $k^2q^4/M$.
For a deviation of $q^2/\sqrt{m\log m}$ above the expectation,
Chebyshev's inequality gives failure probability at most
$k^2 m\log m/M=o(1)$ over the colors and coins. A coloring with no
cover of the asserted weight necessarily fails for every choice of
the coins. This proves the required existence with high probability
over the colors alone. The protocol above yields the bit bound
because $\log q=m\log p$ and $n=kq$.
\end{proof}

\paragraph{A sharper saving over a fixed prime field.}
Combining the four-transmission protocol in Theorem~\ref{thm:affine}
with the two-transmission optimum in Corollary~\ref{cor:two-four} gives,
with high probability under the assumptions of Theorem~\ref{thm:affine},
\[
 D_2(B_H)-D_4(B_H)\ge
 \tfrac12\log\log q+\tfrac12\log\log\log q-O_{p,k}(1).
\]
The next subsection gives a matching bound for the specified message
order when Bob's intermediate reply is bounded.

\subsection{A matching bound for a bounded reply}\label{sec:affine-lower}
We prove a lower bound for $\mathrm{ABA}$ protocols that permits Bob's
reply to use more than a shore index. Write
\[
            d=\log q,\qquad R=\sqrt{d\log d}.
\]
We first bound what a single initial message can accomplish.

\begin{lemma}\label{lem:masks}
For the affine family of Theorem~\ref{thm:affine-all} with independent
fair colors, the following holds with high probability, simultaneously
for every selection of vertices and every assignment of sets. Assign nonempty
sets $M_v\subseteq[\lfloor 2^R\rfloor]$ to any selection of vertices
in the first three parts. Suppose that whenever two selected vertices
in different parts have disjoint sets, their unique host edge is red.
Write $M=\sum_v |M_v|$. Then at most $O(RM)$ host edges have three
selected vertices with pairwise disjoint sets in these parts.
\end{lemma}

\begin{proof}
Call a cross-part pair with disjoint sets a \emph{separated pair}.
Each host edge accounts for at most three such pairs. For a fixed
description with $P$ separated pairs the probability that they all
give red edges is at most $2^{-P/3}$. Thus, with high probability,
any of the descriptions below using $h$ bits and satisfying the
hypothesis has
\begin{equation}\label{eq:mask-event}
                         P=O(h+d).
\end{equation}
This follows by summing $2^h2^{-C(h+d)/3}$ over lengths $h$ for
a large fixed $C$ and the two encoding rules below. Each string
decodes to at most one selection with its assigned sets using only
the uncolored host. In the first encoding we record $t$, list the
parts and field labels, and write each set as a list of fixed-length
indices with its length in unary. This costs $O(td+MR)$ bits,
since $t\le3q$ and each set index takes $O(R)$ bits. It gives
\begin{equation}\label{eq:mask-basic}
                         P=O(td+MR)
\end{equation}
for every nonempty selection, including any restriction of it.

Project the edges being counted onto their first three vertices.
This gives distinct triples since two coordinates determine an edge.
Repeatedly remove any vertex of current degree less than $R|M_v|$
and all its current triples. Each removed triple is charged to the
first vertex of it removed, so at most $RM$ triples are lost.
For the remaining selection, reuse $t,M,P$ for its vertex count,
sum of set sizes, and number of separated pairs. If no triple
remains we are done. If $MR\ge td$, then~\eqref{eq:mask-basic}
gives $P=O(MR)$, which bounds the number of triples because each
separated pair determines at most one triple. We may thus assume
$MR<td$, so $P=O(td)$.

\paragraph{When many vertices remain.}
Suppose $t\ge d^8$. Set $a=\lfloor(\log t)/8\rfloor$ and call a vertex
heavy if $|M_v|>a$. There are at most $M/a$ heavy vertices. Among
the other vertices, consider the graph of separated pairs.
An induced matching (a matching with no further edges among its
endpoints) has size at most $3\cdot4^a$. We use the set-pairs inequality
of Bollob\'as~\cite{Bollobas}. Fix two parts and
write the matched sets as $(A_i,B_i)$. Each $A_i$ is disjoint from
$B_i$ but meets every $B_j$ with $j\ne i$. In a uniform random ordering
of the ground set, the events that all of $A_i$ precedes all of $B_i$
are mutually exclusive, since two cross intersections would have to
precede one another. Each event has probability at least $4^{-a}$.
Summing over the three choices of parts proves the assertion.

If a maximal matching has $l>0$ edges, form a graph on these $l$
edges by joining two when an extra edge links their endpoints.
This graph has at most $P$ edges. The vertices preceding all their
neighbors in a random ordering form an independent set of expected
size $\sum_x 1/(1+\deg x)\ge l^2/(l+2P)$ by Cauchy--Schwarz.
Such an independent set gives an induced matching, so
$l^2/(l+2P)\le 3\cdot4^a$. Solving for $l$ shows that the endpoints $C$ of the
maximal matching form a vertex cover of size
\[
 |C|=O(4^a+\sqrt{4^a td})=O(t^{5/8}\sqrt d)=O(t/d^2).
\]
This also holds when $l=0$. Let $B$ consist of $C$ and the heavy
vertices. A remaining triple cannot have two vertices outside $B$,
since they would form a separated pair among the light vertices
missed by the vertex cover $C$. Thus every remaining triple has at
least two vertices in $B$. Also $|B|=O(M/\log t)$, using $M\ge t$ and
$\log t\le d+2$. If $\log t>R$, apply~\eqref{eq:mask-basic}
only to $B$. It yields $O(Md/R+MR)=O(MR)$ separated pairs there,
which suffice to count all remaining triples.

\paragraph{Encoding the vertex labels when $\log t\le R$.}
For each selected vertex introduce a formal vector $x_v$, starting
with the standard basis of $\mathbb F_q^t$. Take the quotient by
the relations
\[
 (a_2-a_3)x_u+(a_3-a_1)x_v+(a_1-a_2)x_w=0
\]
for the remaining triples $(u,v,w)$ in part order. We use the same
letters for the images in this quotient. The actual field labels
satisfy all relations, so they are the images of the $x_v$ under a
single linear map to $\mathbb F_q$. In particular, within any one
part the vectors are distinct. If the quotient has dimension $b$,
we encode a basis of the relation space by at most $t$ triples of
indices. With the parts of the vertices known, the decoder recovers
the quotient from this list and chooses a basis by scanning the
vectors $x_v$ in index order. The images of that basis in $\mathbb F_q$
determine all field labels. This costs $O(t\log t+bd)$ bits beyond
the part and set lists.
We bound $b$ to make this cheaper than naming the labels separately.

Choose a basis of the quotient among the $x_v$. For a finite nonempty
set $T$ of vectors the total number of ordered pairs in $T^2$ whose
difference is a basis vector is at most $|T|\log |T|$. Theorem~2
of Lev~\cite{LevIso} gives the stronger bound
$|T|\log |T|/(2(1-1/p))$ in characteristic $p$ by bounding the
edge boundary in the basis directions. Here is a short proof of
the estimate we need. In basis coordinates each point contributes
at most one pair in each
direction, and only when its coordinate line contains a second point
of $T$. For a uniform vector $Z$ in $T$ the average logarithm of
the number of points on its $i$th coordinate line is the conditional
entropy $H(Z_i\mid Z_{-i})$ in bits, where $Z_{-i}$ lists the other
coordinates. The conditioning on $Z_{-i}$ includes all earlier
coordinates in the basis order, so the sum is at most $H(Z)=\log |T|$
by the chain rule and the fact that conditioning reduces entropy.

Each triple through a basis vertex expresses its vector as a difference
of two fixed scalar multiples of the other vectors, by the displayed
relation. The scalars depend only on the parts. For a fixed basis
vertex these pairs are distinct by linearity and distinctness within a
part. Pairs arising from distinct basis vectors are distinct because
the difference determines the vector. If the other two vertices lie
in a set of $s$ vertices for every triple through the basis vertices
under consideration, take $T$ to be the union of the requisite scalar
multiples of their vectors. There are only a constant number of
scalars, so the sum of degrees of those basis vertices is $O(s\log(2s))$.

For $t<d^8$ we have $\log t<R$ for large $d$. Taking $s=t$ and using
the minimum degree $R$ gives $b=O(t\log d/R)$. For $t\ge d^8$ the
same degree-sum bound, now with minimum degree $Ra$ on heavy
basis vertices, gives $O(t\log t/(Ra))=O(t/R)$ of them. In $B$ there
are at most $|C|=O(t/d^2)$ further basis vertices. For a basis vertex
outside $B$, both other vertices of every incident triple belong to $B$.
Taking $s=|B|$ gives $O(|B|\log t/R)=O(M/R)$ basis vertices outside $B$.
Thus $bd=O(MR)$ in both ranges of $t$, using $R^2=d\log d$ and $t\le M$.
Since $\log t\le R$, the entire description takes $O(MR)$ bits.
Equation~\eqref{eq:mask-event} gives $P=O(MR+d)$. Each vertex in a
remaining triple has degree at least $R$ and no two of its incident
triples can use the same partner in another part. Hence $t\ge R$,
and $MR\ge R^2\ge d$ for large $d$. This bounds the remaining triples
by $O(MR)$.
\end{proof}

\begin{theorem}\label{thm:affine-tight}
In the model of Theorem~\ref{thm:affine}, restrict $\mathrm{ABA}$
protocols to those in which Bob's first transmission has length at
most $\lfloor R\rfloor$ bits. With high probability the
minimum leaf count and minimum bit cost in this class are, respectively,
\[
        \Theta_{p,k}(q^2/R)
        \qquad\text{and}\qquad
        2\log q-\tfrac12\log\log q-\tfrac12\log\log\log q+O_{p,k}(1).
\]
\end{theorem}
\begin{proof}
The square protocol uses only $\lceil\log(k+1)\rceil$ reply bits,
so Theorem~\ref{thm:affine} gives the upper bounds for large $q$,
using $R\asymp_p\sqrt{m\log m}$. For the lower bounds, work on the
event of Lemma~\ref{lem:masks}, with at least $q^2/3$ red edges and
every vertex mixed. The latter two properties hold with high
probability by the estimates in Corollary~\ref{cor:two-four}.

Fix a first message of Alice. Let $A$ be its red family and
$W=\bigcup_{e\in A}e$. Bob's replies partition the blue edges into
classes $C_j$. Put $S_j=W\cap\bigcup_{f\in C_j} f$. Let $l_j$ be the number of
possible final messages of Alice on reply $j$. We claim that
\begin{equation}\label{eq:reply}
 |S_j|\le k^3 l_j,\qquad
 |\{e\in A:|e\cap S_j|\ge2\}|\le k^2 l_j .
\end{equation}

Consider a single final message class $F\subseteq A$. Every edge
in $F$ meets exactly the same subfamily $C^+\subseteq C_j$, since
Bob must determine the answer from his input and the transcript.
Thus the vertices in $\bigcup_{e\in F}e$ touched by $C_j$ are
exactly its intersection with $\bigcup_{f\in C^+}f$.
If $|F|\le k^2$, at most $k^3$ vertices and
at most $k^2$ edges can contribute. If $C^+=\varnothing$, neither
count has any contribution.

Suppose then that $|F|>k^2$ and $C^+$ is nonempty. Fix an edge of
$C^+$. Every member of $F$ meets it, so more than $k$ members of $F$
pass through some vertex $v$ of that edge. They are pairwise disjoint
away from $v$. Every edge of $C^+$ must meet all of them, which
forces it to contain $v$. If $|C^+|>k$, the same argument applied
to the blue edges through $v$ forces every member of $F$ to contain
$v$. By linearity, each then meets the union of $C^+$ only at $v$.

It remains to consider $1\le |C^+|\le k$, when the union of $C^+$
has at most $k^2$ vertices. A red edge through $v$ meets this union
only at $v$. If $|C^+|=1$, no red edge meets the union twice. If
$|C^+|\ge2$, fix two of its blue edges. Every red edge in $F$
avoiding $v$ contains one vertex from each of the two edges away
from $v$. There are at most $(k-1)^2$ such red edges, since each
pair of vertices determines at most one edge. Summing the two
bounds over the $l_j$ classes $F$ gives~\eqref{eq:reply}.

By prefix-freeness there are at most $2^{\lfloor R\rfloor}$
replies to the fixed first message, so we may index them in
$[\lfloor 2^R\rfloor]$.
For $v\in W$ in the first three parts take
$M_v=\{j:v\in S_j\}$. These sets are nonempty because each vertex
of $W$ is mixed and every blue input is still possible after Alice's
first message. Two vertices of a
blue edge share the reply on that edge whenever both belong to $W$,
so the hypothesis of Lemma~\ref{lem:masks} holds. If two vertices
of an edge in $A$ have a common reply index $j$, both belong to
$S_j$. Thus apart from the $O_k(\sum_j l_j)$ exceptions counted
by~\eqref{eq:reply}, the edges in $A$ have pairwise disjoint sets
on their first three vertices. The sum of the set sizes is at most
$\sum_j |S_j|$, so Lemma~\ref{lem:masks} and~\eqref{eq:reply} give
$|A|=O_k(R\sum_j l_j)$. Summing over initial messages counts all
red edges. Each distinct transcript through Alice's last message
has a reachable leaf below it, so $q^2/3\le O_k(RL)$ for the number
$L$ of reachable leaves of the protocol. A protocol with these
$L$ leaves has depth at least $\log L$.
\end{proof}

\appendix
\section{Restrictions on binary protocols}\label{app:binary}
For fixed $k\ge3$, Theorems~\ref{thm:linear} and~\ref{thm:rounds}
bound the maximum over colored linear $k$-uniform hosts by
\[
 2\log n-\log\log n-O_k(1)\ \le\ \max_{H:\,|V(H)|=n} D(B_H)
                 \ \le\ 2\log n+O_k(1).
\]
The opening-message inequality~\eqref{eq:opening} gives only its
baseline bound when the first message is one bit. We give further
necessary conditions for binary protocols by counting how the sets
$W_u$ of mixed vertices split, how often a pair remains mixed on
different branches, and how many pairs of leaf labels are available
to recover an edge color. Throughout we prune unreachable branches
and contract unary nodes. For fixed parameters, the three lower
bounds and Theorem~\ref{thm:prefix} hold on a common sequence of
hosts. The additional host properties used below hold with high
probability in the selection experiment of Section~\ref{sec:rounds}.

\subsection{Splitting the sets of mixed vertices}
Fix $0<\beta<(k-2)/(k-1)$. For a binary protocol with $L$ leaves
and depth $D$, put
\[
 M=\sum_{u:\,|W_u|>n^\beta}
   \min\bigl\{|W_{u0}\setminus W_{u1}|,\ |W_{u1}\setminus W_{u0}|\bigr\},
\]
where $u0,u1$ are the children of $u$. Each summand counts vertices
that remain mixed only in the child with fewer mixed vertices, with
ties broken arbitrarily. All leaves have at most $k^3$ mixed
vertices by Lemma~\ref{lem:local}, so the sum only involves internal
nodes for large $n$.

\begin{prop}\label{prop:routing}
For every sufficiently large $n$ there are dense linear $k$-uniform
hosts, $k\ge3$ fixed, on which a fair independent coloring gives,
with high probability, simultaneously for all binary protocols,
\[
           (L+M)\log\left(2+\frac{LD}{L+M}\right)
                       =\Omega_{k,\beta}(n^2).
\]
In particular, $D=2\log n-\log\log n+O(1)$ forces $M=\Omega(n^2)$.
If $M=O(L)$, then $D\ge 2\log n-\log\log\log n-O(1)$.
\end{prop}
\begin{proof}
In the host selection of Section~\ref{sec:rounds}, write $p=cn^{2-k}$
for the selection probability. With high probability every vertex
set of size $s\le n^\beta$ induces at most $Cs$ edges for a
sufficiently large integer $C=C(k,\beta)$. Indeed, by~\eqref{eq:bin}
and $|Q|\le s^k$ for the family $Q$ of $k$-sets inside a fixed set
of size $s$, the probability of a violation at size $s\ge1$ is at most
\[
 \binom ns\left(\frac{\mathrm e p s^{k-1}}C\right)^{Cs}
 \le \left(\frac{\mathrm e n}{s}\right)^s
       \left(\frac{\mathrm e c}C n^{2-k+\beta(k-1)}\right)^{Cs}.
\]
Put $\xi=k-2-\beta(k-1)>0$. Taking $C$ with $C\xi>2$
makes the last bound at most $(O_{k,\beta}(n^{-1}))^s$.
Its sum over $s\ge1$ tends to zero. Fix a dense host with
this property.

Stop each branch at the first node $v$ with $|W_v|\le n^\beta$.
At every internal node $W_u=W_{u0}\cup W_{u1}$ because the
nonspeaker's inputs are unchanged and the two children partition
the speaker's inputs. Thus $W_v$ is the union of the mixed sets
at its descendant leaves. The stopped nodes have disjoint sets
of descendant leaves, so $\sum_v |W_v|\le k^3L$ over those nodes.
The union of the edge families induced by the individual sets $W_v$
therefore has size at most $Ck^3L$.

From the truncated tree, its speakers, the sets $W_u$ and the root
vertex types, predict every color as follows. Use the vertex types
on edges touching an unmixed vertex. Elsewhere, for $e\subseteq W_u$,
use a fixed prediction at a stopped node. At an internal node
predict the speaker's color if some child with $e\subseteq W_{ui}$
predicts that color, and the other color otherwise. Outside the
edges induced by the stopped sets this rule is correct whenever
the edge is an actual input at $u$. If the speaker holds the edge,
its chosen child keeps all of $e$ mixed and induction gives the
speaker's color there. If the nonspeaker holds the edge, it remains
an input in both children, so every child containing all of $e$
predicts the nonspeaker's color by induction.

Order children by decreasing mixed-set size, with arbitrary tie breaking.
For every vertex of $W_u$ in increasing order record whether it goes
only to the first child, only to the second, or to both. The root
types and this word determine the supports in preorder. The word
has length at most $k^3LD$ since each level contributes at most
$k^3L$. The second choice occurs $M$ times. Each occurrence of
the third choice contributes one to
$|W_{u0}|+|W_{u1}|-|W_u|$. Summing over the retained internal
nodes telescopes to the sum of the stopped sizes minus
$|W_{\rm root}|$, so at most $M+k^3L$ symbols differ from the first choice.
A word of length $T$ with $h$ exceptions needs at most
$\log\binom Th+h+O(\log(2+T))$ bits by listing the rank of the
exception set and its symbols. Using $\binom Th\le(\mathrm e T/h)^h$
for $h>0$, and allowing the empty set, the whole record takes
\[
       O_k\left(n+(L+M)\log\left(2+\frac{LD}{L+M}\right)\right)
\]
bits including the tree and speakers. To obtain this bound, use
that $x\log(2+T/x)$ increases with $x>0$. The overhead for the word
length and exception count is absorbed by the same estimate.

On the fixed host, each record determines a prediction independent
of the random colors. A fixed prediction makes at most $m/4$ errors
with probability $2^{-\Omega(m)}$ by~\eqref{eq:signs}. A union bound
over records of length at most $c_1m$ bits, for sufficiently small
absolute $c_1>0$, excludes all such predictions with high probability.
Thus either $Ck^3L\ge m/4$ or the record takes $\Omega(m)$ bits.
Since $m=\Theta_k(n^2)$, both alternatives give the claimed inequality.
At the graph bound $L=O(n^2/\log n)$ and $LD=O(n^2)$, so
$M=\Omega(n^2)$ follows from $x\log(2+1/x)\to0$ as $x\downarrow0$.
If $M=O(L)$ and $D\le2\log n$, we get
$L=\Omega(n^2/\log\log n)$ and take logarithms. Larger $D$ already
satisfies the stated lower bound.
\end{proof}

\subsection{Repeated occurrences of a pair of vertices}
Fix a constant $C$ and choose $0<c_0<1$, $0<\eta<c_0(k-2)/k$ and
$0<\varepsilon<1/2$. Set $t=\lfloor c_0\log n\rfloor$ and
$h=\lfloor\eta\log n\rfloor$. Refine accepting leaves to a single
shared vertex as in Theorem~\ref{thm:linear}. This adds at most
$3\lceil\log k\rceil$ bits. The mixed set at a leaf now has size
at most one.

For a player strategy $\sigma$, call a path \emph{compatible}
with $\sigma$ if it agrees with $\sigma$ at each move of that
player. Given a $k$-set $e$, consider compatible paths from the root
of length at most $t$ that end at a node $u$ with $e\subseteq W_u$.
On each path count the opponent moves for which the unused child
leads to a compatible continuation to depth $t$ with at least two
vertices of $e$ still mixed. The \emph{cost} of $\sigma$ for $e$ is
the maximum of these counts, or zero if there is no such path.
For an actual input $e$ let $b(e)$ be this cost for the strategy
prescribed by $e$ for its holder. The unused subtrees on a path
are disjoint. By choosing one continuation from each counted
subtree and applying the pigeonhole principle, some pair from $e$
is mixed at at least $b(e)/\binom{k}{2}$ distinct nodes at depth $t$
reachable with input $e$.

\begin{prop}\label{prop:repeat}
There are dense linear hosts as in Proposition~\ref{prop:routing}
on which, with high probability over independent fair colors, the
following holds simultaneously for every protocol of depth at most
$2\log n+C$ before refinement.
For all nonnegative integers $h_A+h_B=h$, at least
$(1/2-\varepsilon)m$ edges $e$ have $b(e)>h_X$ for their holder
$X\in\{A,B\}$. In particular,
\[
             \sum_{e\in H} b(e)\ge (1/2-\varepsilon)m(h+1).
\]
\end{prop}
\begin{proof}
Keep the refined tree through depth $t$ with speakers and all its
sets $W_u$. This costs $O(n2^t)=o(n^2)$ bits. For a hypothetical
$k$-set $e\subseteq W_{\rm root}$, call a player's strategy admissible
if at every node $u$ of that player before depth $t$ reachable under
its own choices, the chosen child $v$ satisfies
$e\cap W_u\subseteq W_v$. If $e$ is an actual input of the speaker,
it remains possible in its chosen child, and the nonspeaker's family
is unchanged. So the strategy of the holder is admissible. Call a
strategy of player $X$ cheap if its cost for $e$ is at most $h_X$.

Play two opposing cheap admissible strategies for the same $e$
against each other. They keep all of $e$ mixed and must reach
depth $t$, since earlier leaves have at most one mixed vertex.
Call the node reached a possible endpoint for $e$. At each node
$v$ of depth $t$ form a graph $P_v$ from the pairs in all $k$-sets
having $v$ as a possible endpoint. Include all choices of strategies.
These graphs are determined by the prefix record alone.

For any vertex pair $p$, take the union of paths to the endpoints
$v$ with $p\in E(P_v)$. We claim this tree has at most $2^h$ endpoints.
Fix a path and a pair of cheap admissible strategies witnessing it
for $e\supseteq p$. At a branching node on the path there is a
second witnessing path, for some $e'\supseteq p$, that takes the
other child. Keep the original strategy of the player who does
not speak at the branching node and use the other path's strategy
for the speaker. Both strategies agree with the common prefix,
and together they take the other child. From there, each preserves
$p$ at its own moves, since $p$ is contained in both $e$ and $e'$.
They cannot stop before depth $t$ with both vertices still mixed.
The unused branch therefore counts toward the cost of the original
nonspeaker's strategy. The original path ends with all of $e$ mixed,
so the number of branches charged to either original strategy is
at most its cost. The total is at most $h_A+h_B$.
Contracting unary nodes proves the claim and gives
\[
               \sum_v |E(P_v)|\le \binom n2\,2^h\le n^{2+\eta}.
\]

Choose $a$ with $2\eta/(k-2)<a<c_0-\eta$, possible by the choice
of $\eta$. Call $v$ heavy if $|E(P_v)|\ge n^{2-a}$. There are at
most $n^{a+\eta}$ heavy nodes. At each disclose the entire subtree
with speakers and refined output labels. Each has at most
$2^{2\log n+C+3\lceil\log k\rceil-t}=O_{k,C}(n^{2-c_0})$ leaves,
so all disclosures cost $O_{k,C}(n^{2-c_0+a+\eta}\log n)=o(n^2)$
bits. For the remaining nodes let $Q$ be the union of the families
of $k$-cliques in their graphs. The closed-walk estimate used
after~\eqref{eq:exceptions} gives
\[
 |Q|\le\sum_{v\text{ not heavy}}(2|E(P_v)|)^{k/2}
       =O_k(n^{k-\gamma}),\qquad \gamma=a(k-2)/2-\eta>0.
\]
The prefix record and the thresholds determine $Q$ without access
to the host or its colors. With $u=\lceil n^2/\log n\rceil$,
the probability in~\eqref{eq:bin} is at most
$(O_k(n^{-\gamma}\log n))^u=2^{-\Omega_\gamma(n^2)}$.
A union bound covers the $2^{O(n^{1+c_0})}$ prefix records and the
$h+1$ threshold splits, since $c_0<1$. It suffices to include
records with the displayed bound on $|Q|$, which can be checked
before the host is chosen. Fix a dense host satisfying
$|Q\cap H|<u$ for all these records as well as the earlier host
requirements.

Store the root vertex types to classify edges touching an unmixed
vertex. On every other edge test each player for a cheap admissible
strategy that extends at every reachable heavy node $v$ to a strategy
respecting the label subtrees of all vertices of $e\cap W_v$.
The disclosed trees suffice for this test by the definition of
respecting a label subtree in Lemma~\ref{recover}. If $b(e)\le h_X$,
the actual holder passes by using its input strategy throughout.
If both players pass, play their two prefix strategies against
each other. Their joint endpoint cannot be heavy, since playing
the extensions there would preserve every vertex of $e$ to a
refined leaf. At a nonheavy endpoint all pairs from $e$ belong
to $P_v$, so $e\in Q$. Predict the unique passing color whenever
one exists and use a fixed fallback otherwise. Outside $Q$ an
error therefore requires $b(e)>h_X$ for the holder.

All the predictions use $o(m)$ bits. By~\eqref{eq:signs} and a union
bound, every such prediction makes at least $(1/2-\varepsilon/2)m$
errors with high probability, simultaneously over the protocols
and thresholds. Subtract the at most $u$ exceptional edges and use
$u=o(m)$ to get the first claim. Sum it over $h_A=0,\ldots,h$ with
$h_B=h-h_A$. For each edge the threshold of its holder visits each
integer between zero and $h$ once, so the edge is counted at most
$b(e)$ times. This proves the second claim.
\end{proof}

Taking $h_A,h_B$ as equal as possible forces a positive fraction of
edges to have $\Omega_k(\log n)$ counted branches for suitable fixed
parameters. The count is over edges. A single node at the cut may
serve many of them, so it does not give a quadratic leaf bound.

\subsection{Counting comparisons below a cut}
For any fixed dense linear host, we now measure how many pairs of
leaf labels are available to distinguish the two colors below a
cut. A \emph{cut} is a set $\mathcal C$ of nodes meeting each
root-to-leaf path exactly once. Choose it in the pruned binary tree
before refining the accepting leaves.
Refine the protocol's accepting leaves as in Theorem~\ref{thm:linear} and
write $d_v(x)$ for the number of leaves labeled $x$ below $v$.
For an edge $e$ with all vertices mixed at the root, call a strategy
admissible through the cut if each of its moves $u\to u'$ before the
cut preserves $e\cap W_u$ whenever reachable under its own choices,
as in Proposition~\ref{prop:repeat}. Let $\mathcal C(e)$ consist of the
cut nodes reached by playing two such opposing strategies for $e$
against each other. Every such node has $e\subseteq W_v$. Take
$\mathcal C(e)=\varnothing$ if $e$ touches an unmixed vertex. Put
\[
 Q(e)=\sum_{v\in\mathcal C(e)}
             \ \min_{\{x,y\}\subseteq e} d_v(x)d_v(y).
\]
The minimum is over distinct vertices $x,y$ of $e$. At a joint
endpoint every label from $e$ occurs, so the minimum counts the
cross-label pairs of copies of the two least frequent labels from $e$.

\begin{prop}\label{prop:compare}
Fix $k\ge3$, $\rho>0$ and $0<\varepsilon<1$. On any fixed linear
$k$-uniform host with $m\ge\rho n^2$ edges, with high probability
over fair independent colors the following holds simultaneously
for every protocol with $L$ leaves, every cut of size $p$ and
every integer $B\ge1$. If $Q(e)\le B$ on at least
$\varepsilon m$ edges, then
\begin{equation}\label{eq:orders}
 p+L\log\left(2+\frac{np+mB}{L}\right)
                   =\Omega_{k,\rho,\varepsilon}(n^2).
\end{equation}
In particular, for $p\le n$ and $L=o(n^2)$, at least
$(1-\varepsilon)m$ edges satisfy
\[
                    Q(e)\ge 2^{c_{k,\rho,\varepsilon} n^2/L}.
\]
At depth $2\log n-\log\log n+O(1)$ this lower bound is a positive
power of $n$. Conversely, if $p\le n$ and $Q(e)=O(1)$ on a
fixed positive fraction of edges, then $L=\Omega(n^2)$ and
$D\ge 2\log n-O(1)$.
\end{prop}

\begin{proof}
\textbf{Deciding which player can preserve two labels.}
Use the usual left-to-right order of the leaves and a second order
obtained by reversing the children at every Bob node. The relative
permutation is built by direct and skew sums~\cite[Section~3.1]{BoseBussLubiw}.
Two leaves
occur in the same relative order exactly when Alice speaks at their
lowest common ancestor. Keep only the leaves carrying the two
labels under test and suppress unary nodes. Both orders restrict to
the orders given by this same rule on the smaller tree. The strategy
test from Lemma~\ref{recover} is preserved by this pruning, as in
Lemma~\ref{lem:local}.

At a node with both labels, its speaker can respect both if some
child has both labels and the speaker can respect both from that
child. If no child qualifies, the other player can respect both by
induction in every child containing both. In a child with a single
label, that player can keep it at its own moves by following a child
in the label subtree. Exactly one player can
respect both, since two opposing strategies would end at a leaf
with both labels.

Merge adjacent nodes with the same speaker into one move with
several children. The speaker can choose any exit of the merged
group with both labels present and a successful continuation.
Every intermediate node on the path to such an exit also has
both labels. Thus merging preserves the test. It also preserves
the speaker at each pair's lowest common ancestor. The resulting
tree has alternating speakers.

The two orders determine this last tree up to the order of siblings,
which does not affect the test. Join two leaves when the orders agree.
The resulting graph is a cograph, and the merged tree is its
cotree~\cite{CorneilLerchsBurlingham}. For completeness, we give
the reconstruction.
At a Bob root there are no edges between different children, and
each child induces a connected graph, being a singleton or having
an Alice root with every cross-child edge present. The components
are therefore exactly the children. At an Alice root the same holds
for the complement. Since a disconnected graph on at least two
vertices has connected complement, the root speaker and its children
are determined. Recurse within each child. This argument uses
comparisons also between copies of the same label.

\textbf{Recording the comparisons.}
Record the prefix through the cut, with its speakers, in $O(p)$ bits,
since it is a full binary tree with $p$ leaves. Record the root vertex
types in $O(n)$ bits and record all $np$ integers $d_v(x)$. Their sum
is at most $k^3 L$, so the number of possible tables is at most
$\binom{np+k^3L}{k^3L}$ by adding a slack variable. At a cut node
$v$, the set $W_v$ consists precisely of the labels with $d_v(x)>0$.
At an earlier node the mixed set is the union of its children's
mixed sets, since the nonspeaker's input family is unchanged.
Hence the decoder can compute admissibility and all sets
$\mathcal C(e)$ from the prefix and table alone.
At each cut node, number the copies of each label in their first
order within that label. These indices identify the copies before
any comparisons between distinct labels are decoded. The decoder
knows the host and can compute which edges have $Q(e)\le B$.
For each such edge and each contributing $v$, choose a
minimizing pair by a fixed tie rule. Request both orders on the
copies of these two labels at $v$. The list of requested comparisons
is determined before seeing the orders. Comparisons between different
labels number at most $mB$ per order by the definition of $Q(e)$.
For comparisons within a label, if the label is requested at a
node then its multiplicity there is at most $B$, since it is paired
with another label of positive multiplicity and their product is at
most $B$. Thus each copy has at most $B-1$ partners with the same
label at that node. Counting each comparison only once gives
$O_k(LB)$ more per order. We may assume $L\le m$, since otherwise
the $L$ term in~\eqref{eq:orders} suffices. Each list therefore has
$O_k(mB)$ distinct comparisons.

To encode all answers for one order, take the graph on the at most
$k^3L$ copies whose edges are the distinct requested comparisons.
Orient each edge from the earlier to the later copy. This orientation
is acyclic and is determined by its indegree
vector~\cite[Lemma~4.3]{CorryPerkinson}. Indeed, if another
orientation has the same indegrees, the edges on which the two differ
have equal in- and out-degree at every vertex in the first orientation.
If nonempty they contain a directed cycle. The vector is a list of
nonnegative integers with sum at most $O_k(mB)$. As for the table,
counting such lists for both orders and taking logarithms costs
$O_k(L\log(2+mB/L))$ bits. With the prefix and table this gives
a total of
\[
                 O_k\left(n+p+L\log\left(2+
                              \frac{np+mB}{L}\right)\right)
\]
bits. The parameters need only $O_k(\log n)$ bits. Indeed
$p\le L\le m$, and $B$ may be capped at $(k^3L)^2$ because
$Q(e)\le(\sum_{v,x}d_v(x))^2\le(k^3L)^2$ for every $e$.
Capping $B$ leaves the set of requested comparisons unchanged and
can only decrease the bound on the description length.

\textbf{Decoding the colors.}
For every edge with $Q(e)\le B$, at each contributing cut node use
the two orders to predict the player who can respect the chosen
pair. If the input is possible there, its holder can respect both
labels by Lemma~\ref{recover}, so the prediction gives its color.
To decide the color at the root, use the recorded vertex types if
the edge has an unmixed vertex.
Otherwise test each player for an admissible strategy that wins
the predicted color against every admissible strategy of the
opponent. The actual holder passes because its own strategy is
admissible and the input stays possible at every joint endpoint
reached with it. Both players cannot pass, since playing two
successful strategies against one another would give conflicting
predictions at their common endpoint. If the opponent has no
admissible strategy, only the holder can pass the existence test.
The decoder makes predictions only on the edges with $Q(e)\le B$.

For a fixed description and host, both the set of predicted edges
and their predicted colors are fixed. The probability that the
description is correct on all of them, when there are at least
$\varepsilon m$, is at most $2^{-\varepsilon m}$. A union bound
over descriptions of at most $\lfloor\varepsilon m/2\rfloor$ bits
shows that with probability $1-O(2^{-\varepsilon m/2})$ every
description that succeeds on that many edges exceeds this length.
Since $m\ge\rho n^2$, the $O_k(n)$ cost of the vertex types is
absorbed for large $n$, giving~\eqref{eq:orders}.

For $p\le n$, linearity gives $np+m=O_k(n^2)$. For any $B\ge1$,
the left side of~\eqref{eq:orders} is consequently at most
\[
 n + L\log(2+O_k(n^2/L))+L\log B.
\]
If $L=o(n^2)$, the first two terms are $o(n^2)$. Taking
$B=\lfloor 2^{c n^2/L}\rfloor$ with $c>0$ sufficiently small
therefore forces fewer than $\varepsilon m$ edges with $Q(e)\le B$.
At graph-level depth, $L\le2^D=O(n^2/\log n)$, giving the stated
power of $n$. If $B$ is constant and at least a fixed positive
fraction of edges have $Q(e)\le B$, the same inequality forces
$L=\Omega(n^2)$, and hence $D\ge\log L\ge2\log n-O(1)$.
\end{proof}

\begin{prop}\label{prop:one-endpoint}
Fix $k\ge3$. For arbitrarily large $n$ there are fixed dense
$k$-uniform affine hosts on which, with high
probability over the coloring, a protocol with $o(n^2)$ leaves has
a cut of size at most $n$ with $|\mathcal C(e)|=1$ for every edge.
\end{prop}
\begin{proof}
Let $s$ be a power of two tending to infinity, put $q=s^k$ and
choose the distinct slopes $a_i$ of Section~\ref{sec:affine-all}
in the subfield $\mathbb F_s$ of $\mathbb F_q$. Express $x,y$ in
a fixed $\mathbb F_s$-basis of $\mathbb F_q$. For the edge $E(x,y)$
put $b_j=x_j+a_jy_j$ for $1\le j\le k$. The pair $(b,y)$ determines
$(x,y)$ uniquely. The $j$th coordinate of the label in part $i$ is
\[
                     b_j+(a_i-a_j)y_j .
\]
For fixed $b$ the free parameter is $y\in\mathbb F_s^k$. A vertex
in part $i$ is compatible with $b$ precisely when its $i$th coordinate
is $b_i$. It then determines $y_j$ for all $j\ne i$, leaving $s$
choices of $y_i$. Thus exactly $s$ edges with parameter $b$ contain
that vertex. The chance that these edges have just one color is
$2^{1-s}$. With high probability every compatible pair of a vector
$b$ and a vertex has an incident edge of each color with vector $b$,
since there are at most $nq$ such pairs.

Alice sends her vector $b$ in $\log q$ bits. Work on the event just
proved. Every vector $b$ occurs for some red edge, so the cut after
this message has $q\le n$ nodes. At the cut node indexed by $b$,
the mixed set is exactly the compatible vertices just described.
Each vertex of a given edge $e$ in part $i$ fixes $b_i$, so $e$ is
contained in the mixed set of exactly one cut node. Alice's
strategy for reaching that node preserves all of $e$ along the
path by nesting of the mixed sets. Bob has no move before the cut.
Thus $\mathcal C(e)$ consists of that one node for every host edge,
of either color.

To complete the protocol Bob reports with $k$ bits which coordinates
of his vector $b'$ disagree with $b$. If they differ, take the
first such index $j$.
Alice sends $y_j$. Bob discards every part $i$ with $b_i\ne b'_i$,
since the $i$th coordinates there would differ. In each remaining
part he tests equality of the $j$th coordinates of the two labels.
At most one part can pass, since
\[
                  b_j-b'_j+(a_i-a_j)(y_j-y'_j)=0
\]
has no solution if $y_j=y'_j$ and otherwise determines a unique
slope. Part $j$ was already discarded. Bob names the surviving
part $i$ or reports none. In the
former case Alice sends the $k-2$ other coordinates of $y$ outside
$\{i,j\}$. Bob can then compare the full label in part $i$ because
its $i$th coordinate is $b_i$ and does not depend on $y_i$.
He returns the answer bit.
The total is at most $\log q+(k-1)\log s+O_k(1)$ bits.

If $b=b'$, the two edges intersect exactly when their free vectors
differ in one coordinate. Apply the box removal argument of
Theorem~\ref{thm:affine-all} to this product of $k$ sets of size $s$,
with $r=\log s$ and $s^k=q$ points in place of $q^2$. The ambient
product is already a grid, so the density estimate applies directly.
Assigning weight $t^{k-1}$ to each box of side $t$, including
singletons, gives total weight $W=O_k(q/(\log s)^{1/(k-1)})$.
Alice names her red box using the prefix code of Lemma~\ref{code}.
Bob's blue vector lies outside the box. If at least two of its
coordinates are outside the corresponding sides, the answer is zero.
Otherwise Bob names the unique outside coordinate. The two edges meet
exactly when their other coordinates agree, which Bob checks after
Alice sends their $k-1$ indices in the box. The cost after the initial
vector $b$ is at most $\log W+O_k(1)$, including the box codeword.
Since $\log q=k\log s$, the total depth in both cases is at most
\[
               2\log q-\frac{\log\log q}{k-1}+O_k(1)
\]
in both cases. Exponentiating gives $o(n^2)$ leaves since $n=kq$.
\end{proof}


\begingroup
\small
\begin{thebibliography}{99}\raggedright
\setlength{\itemsep}{1pt}
\setlength{\parsep}{0pt}
\bibitem{AKK} A.~Ambainis, M.~Kokainis and R.~Kothari.
\href{https://doi.org/10.4230/LIPIcs.CCC.2016.4}{Nearly optimal separations between communication (or query) complexity and partitions}.
\emph{Proc. CCC}, LIPIcs 50 (2016), 4:1--4:14.

\bibitem{All} E.~Allender.
\href{https://doi.org/10.1007/978-3-319-50062-1_6}{The complexity of complexity}.
In \emph{Computability and Complexity}, Springer, 2017, 79--94.
\href{https://scholarship.libraries.rutgers.edu/esploro/outputs/bookChapter/The-Complexity-of-Complexity/991031549873504646}{Author manuscript}.

\bibitem{AlonSubgraphs} N.~Alon.
\href{https://doi.org/10.1007/BF02761855}{On the number of subgraphs of prescribed type of graphs with a given number of edges}.
\emph{Israel J. Math.} 38 (1981), 116--130.

\bibitem{AlonCayley} N.~Alon.
\href{https://doi.org/10.1016/j.ejc.2013.05.007}{The chromatic number of random Cayley graphs}.
\emph{European J. Combin.} 34 (2013), 1232--1243.

\bibitem{BCGMP} A.~Bhattacharya, S.~Chakraborty, A.~Ghosh, G.~Mishra and M.~Paraashar.
\href{https://doi.org/10.1007/s00037-022-00225-6}{Disjointness through the lens of Vapnik--Chervonenkis dimension: sparsity and beyond}.
\emph{Comput. Complexity} 31 (2022), article 9.

\bibitem{Bollobas} B.~Bollob\'as.
\href{https://doi.org/10.1007/BF01904851}{On generalized graphs}.
\emph{Acta Math. Acad. Sci. Hungar.} 16 (1965), 447--452.

\bibitem{BoseBussLubiw} P.~Bose, J.~F. Buss and A.~Lubiw.
\href{https://doi.org/10.1016/S0020-0190(97)00209-3}{Pattern matching for permutations}.
\emph{Inform. Process. Lett.} 65 (1998), 277--283.

\bibitem{BrodyEtAl} J.~Brody, A.~Chakrabarti, R.~Kondapally, D.~P. Woodruff and G.~Yaroslavtsev.
\href{https://doi.org/10.1145/2611462.2611501}{Beyond set disjointness: the communication complexity of finding the intersection}.
\emph{Proc. PODC} (2014), 106--113.

\bibitem{CLT} L.~Csirmaz, P.~Ligeti and G.~Tardos.
\href{https://doi.org/10.1007/s00373-014-1448-7}{Erd\H{o}s--Pyber theorem for hypergraphs and secret sharing}.
\emph{Graphs Combin.} 31 (2015), 1335--1346.
\href{https://arxiv.org/abs/1311.5027}{Preprint}.

\bibitem{CorneilLerchsBurlingham} D.~G. Corneil, H.~Lerchs and L.~Stewart Burlingham.
\href{https://doi.org/10.1016/0166-218X(81)90013-5}{Complement reducible graphs}.
\emph{Discrete Appl. Math.} 3 (1981), 163--174.

\bibitem{CorryPerkinson} S.~Corry and D.~Perkinson.
\href{https://doi.org/10.1090/mbk/114}{Divisors and sandpiles: an introduction to chip-firing}.
American Mathematical Society, Providence, RI, 2018.

\bibitem{ErdosBox} P.~Erd\H{o}s.
\href{https://doi.org/10.1007/BF02759942}{On extremal problems of graphs and generalized graphs}.
\emph{Israel J. Math.} 2 (1964), 183--190.

\bibitem{GPW} M.~G\"o\"os, T.~Pitassi and T.~Watson.
\href{https://doi.org/10.1137/16M1059369}{Deterministic communication vs.\ partition number}.
\emph{SIAM J. Comput.} 47 (2018), 2435--2450.

\bibitem{Green} B.~Green.
\href{https://doi.org/10.1007/s00493-005-0018-2}{Counting sets with small sumset, and the clique number of random Cayley graphs}.
\emph{Combinatorica} 25 (2005), 307--326.
\href{https://arxiv.org/abs/math/0304183}{Preprint}.

\bibitem{HIL} S.~Hirahara, R.~Ilango and B.~Loff.
\href{https://doi.org/10.4230/LIPIcs.CCC.2021.31}{Hardness of constant-round communication complexity}.
\emph{Proc. CCC}, LIPIcs 200 (2021), 31:1--31:30.

\bibitem{HPZZ} D.~Huang, S.~Pettie, Y.~Zhang and Z.~Zhang.
\href{https://doi.org/10.1137/20M1326040}{The communication complexity of set intersection and multiple equality testing}.
\emph{SIAM J. Comput.} 50 (2021), 674--717.

\bibitem{HT} P.~Hrube\v{s} and N.~Talebanfard.
\href{https://doi.org/10.1007/s00454-022-00419-3}{On the extension complexity of polytopes separating subsets of the Boolean cube}.
\emph{Discrete Comput. Geom.} 70 (2023), 268--278.
\href{https://users.math.cas.cz/~hrubes/PDFs/Sep.pdf}{Author copy}.

\bibitem{KarchmerWigderson} M.~Karchmer and A.~Wigderson.
\href{https://doi.org/10.1137/0403021}{Monotone circuits for connectivity require super-logarithmic depth}.
\emph{SIAM J. Discrete Math.} 3 (1990), 255--265.

\bibitem{Kuhn} H.~W. Kuhn.
\href{https://doi.org/10.1002/nav.3800020109}{The Hungarian method for the assignment problem}.
\emph{Naval Res. Logist. Quart.} 2 (1955), 83--97.

\bibitem{KLO} E.~Kushilevitz, N.~Linial and R.~Ostrovsky.
\href{https://doi.org/10.1007/s004930050054}{The linear-array conjecture in communication complexity is false}.
\emph{Combinatorica} 19 (1999), 241--254.
\href{https://web.cs.ucla.edu/~rafail/PUBLIC/26.pdf}{Author copy}.

\bibitem{KW} E.~Kushilevitz and E.~Weinreb.
\href{https://doi.org/10.1145/1536414.1536479}{On the complexity of communication complexity}.
\emph{Proc. STOC} (2009), 465--474.
\href{https://web.archive.org/web/20240413175907id_/https://citeseerx.ist.psu.edu/document?repid=rep1&type=pdf&doi=29d4be4a7811d6d2aec2f5786ab213dc6b4c2d7c}{Archived full author manuscript}
(numbering used here).

\bibitem{KWsmall} E.~Kushilevitz and E.~Weinreb.
\href{https://doi.org/10.1109/FOCS.2009.15}{The communication complexity of set-disjointness with small sets and 0--1 intersection}.
\emph{Proc. FOCS} (2009), 63--72.

\bibitem{LevIso} V.~F.~Lev.
\href{https://doi.org/10.19086/da.3699}{On isoperimetric stability}.
\emph{Discrete Anal.} 2018:14 (2018), 11 pp.

\bibitem{MNSW} P.~B. Miltersen, N.~Nisan, S.~Safra and A.~Wigderson.
\href{https://doi.org/10.1006/jcss.1998.1577}{On data structures and asymmetric communication complexity}.
\emph{J. Comput. System Sci.} 57 (1998), 37--49.

\bibitem{NikiforovBox} V.~Nikiforov.
\href{https://doi.org/10.1016/j.disc.2009.01.008}{Complete $r$-partite subgraphs of dense $r$-graphs}.
\emph{Discrete Math.} 309 (2009), 4326--4331.

\bibitem{Pabbaraju} C.~Pabbaraju.
\href{https://arxiv.org/abs/2608.02533v2}{Optimal unambiguous DNFs and Alon--Saks--Seymour}.
arXiv:2608.02533v2 (2026).

\bibitem{Rodl} V.~R\"odl.
\href{https://doi.org/10.1016/S0195-6698(85)80023-8}{On a packing and covering problem}.
\emph{European J. Combin.} 6 (1985), 69--78.

\bibitem{ST} M.~Sa\u{g}lam and G.~Tardos.
\href{https://arxiv.org/abs/1304.1217}{On the communication complexity of sparse set disjointness and exists-equal problems}.
\emph{Proc. FOCS} (2013), 678--687.

\bibitem{StinsonTD} D.~R.~Stinson.
\href{https://cs.uwaterloo.ca/~dstinson/KPS2.pdf}{Combinatorial aspects of key distribution for sensor networks}.
SAC 2013, lecture slides.

\bibitem{Yannakakis} M.~Yannakakis.
\href{https://doi.org/10.1016/0022-0000(91)90024-Y}{Expressing combinatorial optimization problems by linear programs}.
\emph{J. Comput. System Sci.} 43 (1991), 441--466.

\end{thebibliography}
\endgroup
\end{document}